\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}

\usepackage{booktabs,tabularx,array,longtable}
\usepackage{float}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{enumitem}

\usepackage{natbib}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\usepackage{fancyvrb}

\hypersetup{
  pdftitle={Sums of distinct divisors: practical components, multiscale renewals and interval densities in Erdos problem 859},
  pdfauthor={Mark Kim}
}

\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\crefname{section}{section}{sections}
\Crefname{section}{Section}{Sections}
\crefname{subsection}{section}{sections}
\Crefname{subsection}{Section}{Sections}
\crefname{figure}{figure}{figures}
\Crefname{figure}{Figure}{Figures}
\crefname{table}{table}{tables}
\Crefname{table}{Table}{Tables}
\crefname{appendix}{appendix}{appendices}
\Crefname{appendix}{Appendix}{Appendices}

\newtheorem{theorem}{Theorem}[section]

\newaliascnt{proposition}{theorem}

\aliascntresetthe{proposition}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}

\theoremstyle{definition}

\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}

\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}

\newaliascnt{example}{theorem}

\aliascntresetthe{example}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Ssum}{\mathcal S}
\DeclareMathOperator{\dens}{dens}
\DeclareMathOperator{\Prob}{Pr}
\title{Sums of distinct divisors: practical components, multiscale renewals and interval densities in Erd\H{o}s problem 859}
\author{Mark Kim\thanks{\small{Corresponding author e-mail: m7db@mail.ru}}\\\small{Independent researcher}\\[0.5ex]}
\date{December 15, 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $d_t$ be the natural density of integers $n$ for which $t$ is a sum of distinct positive divisors of $n$, and $\nu_t$ the density of integers representing every member of $[1,t]$. I prove that
\[
 d_t-\nu_t\gg(\log t)^{-0.908}.
\]
More strongly, uniformly for integers $t\ge a\ge3$, the density of \emph{odd} integers representing every integer in $[a,t]$ is $\gg(\log a)^{0.092}/\log t$. The same power gain holds inside every fixed practical-component class. For a practical component $m$ with $y=\sigma(m)+1$, the unrestricted density in that class is $\gg (\log a)^{0.092}/[m(\log(2y))^{4.092}\log t]$ when $a\ge(2y)^{C_0}$, with absolute constants. This gives a power improvement uniformly even for components with $\log y$ a small power of $\log a$. A separate sparse-seed theorem gives a lower bound using divisors of the rough cofactor alone, without any coefficients supplied by the practical part. The construction maintains disjoint additive supports, uses a Fourier covering criterion for several primes, and certifies an adaptive seven-prime renewal by a finite rational recursion. Writing $D(a,t)$ for the unrestricted interval density, I also prove
\[
 D(a,t)\ll\frac{(\log a)^{1-\delta}(\log\log a)^{\delta-3/2}}{\log t}
 \qquad(t\ge a\ge3),
\]
where $\delta=1-(1+\log\log2)/\log2$, complementing a more general two-scale inequality in terms of $D(a,b)$. For fixed $a$, $D(a,t)\asymp_a1/\log t$. Finally, exact coverage-class and graph recursions reduce the prime-valuation cutoff to $t/3$ and give exact single-target densities through selected targets as large as 360. A canonical hypergraph generalization extends the reduction to cutoff $t/k$ whenever $k\le\sqrt t$ and permits exact calculations at $t=380,400$.
\end{abstract}


\newpage
\tableofcontents
\newpage

\section{Introduction and main results}\label{sec:intro}
For a positive integer $n$, define
\[
\Ssum(n)=\left\{\sum_{d\in E}d:E\subseteq\{d:d\mid n\}\right\},
\qquad f(n)=\max\{v:[0,v]\subseteq\Ssum(n)\}.
\]
The empty sum is included, intervals denote their integer points when used as sets of sums, and all logarithms are natural. Write $\sigma$ for the sum-of-divisors function, $P^-(n)$ and $P^+(n)$ for the least and greatest prime factors (with $P^-(1)=\infty$ and $P^+(1)=1$), and
\[
d_t=\dens\{n:t\in\Ssum(n)\},\qquad \nu_t=\dens\{n:f(n)\ge t\}.
\]
\citet{Erdos1970} asked whether $d_t\sim c_1(\log t)^{-c_2}$ with positive constants $c_1,c_2$ (Problem 859 in \citealp{ErdosProblems}). \citet{Hughes} obtained, for sufficiently large $t$,
\begin{equation}\label{eq:known}
d_t\ge\frac{0.79}{\log t},\qquad d_t\ll\frac{(\log\log t)^{\delta-3/2}}{(\log t)^\delta},
\qquad \delta=1-\frac{1+\log\log 2}{\log 2}.
\end{equation}
The exponent $\delta=0.086071\ldots$ arises in the divisor-in-an-interval problem \citep{Ford}. \citet{KK} give a formal refutation of the proposed pure-power asymptotic. Their result is
\[
\liminf_{t\to\infty}\frac{-\log d_t}{\log\log t}=\delta,
\qquad (\log t)^\delta d_t\longrightarrow0.
\]
This determines the lower-limit exponent, but not the upper-limit exponent. In particular it does not establish a lower bound near $(\log t)^{-\delta}$ at every sufficiently large $t$. I address the pointwise lower envelope and the more restrictive problem of simultaneous representation.

For integers $1\le a\le t$ and $1\le u<a$, put
\[
D(a,t)=\dens\{n:[a,t]\subseteq\Ssum(n)\},\quad
E(u,a,t)=\dens\{n:[a,t]\subseteq\Ssum(n),\ f(n)\le u\}.
\]
These densities exist because the conditions depend only on $n$ modulo $\operatorname{lcm}(1,\ldots,t)$. In particular $D(t,t)=d_t$ and $D(1,t)=\nu_t$.

\begin{theorem}[Uniform practical-component bound]\label{thm:main}
There is an absolute constant $C_0>0$ with the following property. Let $m$ be practical, let $y=\sigma(m)+1$, and let $t\ge a\ge(2y)^{C_0}$ be integers. Then
\begin{equation}\label{eq:mainuniform}
 \dens\{n:g(n)=m,\ [a,t]\subseteq\Ssum(n)\}
 \gg
 \frac{(\log a)^{92/1000}}{m(\log(2y))^{4+92/1000}\log t}.
\end{equation}
Here $g(n)$ is the largest practical divisor of $n$, defined in \cref{sec:components}, and the implied constant in \eqref{eq:mainuniform} is absolute. In particular for each fixed practical $m$,
\begin{equation}\label{eq:main}
 \dens\{n:g(n)=m,\ [a,t]\subseteq\Ssum(n)\}
 \gg_m \frac{(\log a)^{92/1000}}{\log t}
\end{equation}
for all sufficiently large $a$ and uniformly in $t\ge a$.
\end{theorem}
\begin{corollary}[Growing practical components]\label{cor:growing}
Put $\eta=92/1000$. For fixed $0<\beta<1$, uniformly for all practical $m$ with $y=\sigma(m)+1\le\exp((\log a)^\beta)$ and $t\ge a$ sufficiently large depending on $\beta$,
\[
 \dens\{n:g(n)=m,\ [a,t]\subseteq\Ssum(n)\}
 \gg_\beta \frac{(\log a)^{\eta-(4+\eta)\beta}}{m\log t}.
\]
In particular this is a power improvement over $1/(m\log t)$ for $\beta<\eta/(4+\eta)$. In the conditional normalization of \cref{sec:components} one has
\[
 V_{a,t}(\sigma(m))\gg_\beta
 \frac{(\log a)^{\eta-(3+\eta)\beta}}{\log t},
\]
giving a power improvement over $1/\log t$ for $\beta<\eta/(3+\eta)$.
\end{corollary}
\begin{proof}
For large $a$ the bound on $y$ implies $a\ge(2y)^{C_0}$, and $\log(2y)\ll(\log a)^\beta$. The conditional claim uses $\alpha_m\asymp1/(m\log(2y))$ in \cref{sec:components} and divides \eqref{eq:mainuniform} by this density.
\end{proof}
\begin{theorem}[Rough-cofactor representation]\label{thm:rough}
There are absolute constants $C_0,C_1>0$ such that under the assumptions of \cref{thm:main},
\begin{equation}\label{eq:roughuniform}
 \dens\{n:g(n)=m,\ [a,t]\subseteq\Ssum(n/m)\}
 \gg \frac{\exp(-C_1\sqrt y\log(2y))}{m\log t}
 \left(\frac{\log a}{\log(2y)}\right)^{92/1000}.
\end{equation}
This estimates the stronger event of using only divisors of the rough cofactor, not any other divisors of $n$.
\end{theorem}
\begin{corollary}[Growing cutoffs for rough-cofactor representation]\label{cor:roughgrowing}
For every $\varepsilon,\gamma>0$ and all sufficiently large $a$ depending only on these parameters, uniformly for $t\ge a$ and every practical $m$ satisfying
\[
 \sigma(m)+1\le
 \frac{(\log\log a)^2}{(\log\log\log a)^{2+\varepsilon}},
\]
one has
\[
 \dens\{n:g(n)=m,\ [a,t]\subseteq\Ssum(n/m)\}
 \gg \frac{(\log a)^{92/1000-\gamma}}{m\log t}.
\]
\end{corollary}
\begin{proof}
Put $L_2=\log\log a$ and $L_3=\log\log\log a$. The assumption gives $\sqrt y\log(2y)\ll L_2/L_3^{\varepsilon/2}=o(L_2)$, whereas $\log\log(2y)=o(L_2)$. Also $a\ge(2y)^{C_0}$ for sufficiently large $a$. Thus the factors involving $y$ in \eqref{eq:roughuniform}, other than $1/m$, cost at most $(\log a)^\gamma$ for large $a$.
\end{proof}
\begin{theorem}[Odd integers]\label{thm:odd}
Uniformly for all integers $t\ge a\ge3$,
\begin{equation}\label{eq:odd}
 E(1,a,t)=\dens\{n\text{ odd}:[a,t]\subseteq\Ssum(n)\}
 \gg\frac{(\log a)^{92/1000}}{\log t}.
\end{equation}
\end{theorem}
\begin{corollary}[Pointwise envelope]\label{cor:main}
For all integers $t\ge3$,
\[
 d_t-\nu_t\ge E(1,t,t)\gg(\log t)^{-908/1000}.
\]
In particular
\[
 \delta\le\limsup_{t\to\infty}\frac{-\log d_t}{\log\log t}\le0.908,
 \qquad d_t/\nu_t\longrightarrow\infty.
\]
More generally \eqref{eq:odd} holds as a lower bound for $E(u,a,t)$ for every $1\le u<a$ with $a\ge3$.
\end{corollary}
\begin{proof}
By \cref{thm:odd}, the event counted by $E(1,t,t)$ is disjoint from $\{f(n)\ge t\}$. The estimate for $\nu_t$ is recalled in \eqref{eq:nu}. The final claim follows from inclusion of events.
\end{proof}

\begin{theorem}[Interval upper bound]\label{thm:upper}
Uniformly for integers $t\ge a\ge1$, $t\ge2$,
\[
 D(a,t)\ll\min\left\{\frac{\log(2a)}{\log t},\frac{(\log\log t)^{\delta-3/2}}{(\log t)^\delta}\right\},
\]
with the second term understood for $t\ge3$. Consequently for fixed $a\ge1$, $D(a,t)\asymp_a1/\log t$; for fixed $a\ge3$, also $E(1,a,t)\asymp_a1/\log t$.
\end{theorem}

\begin{theorem}[Two-scale and moving-interval upper bounds]\label{thm:twoscale}
For $1\le a\le b\le t$, $b\ge2$, uniformly,
\begin{equation}\label{eq:twoscale}
 D(a,t)\ll \frac{\log(2b)}{\log t}\,D(a,b)(1+\log(1/D(a,b))).
\end{equation}
In particular $D(a,t)\ll (\log(2a)/\log t)d_a(1+\log(1/d_a))$ for $a\ge2$. A weighted divisor-in-an-interval estimate gives the stronger unconditional moving-endpoint bound
\[
 D(a,t)\ll \frac{(\log a)^{1-\delta}(\log\log a)^{\delta-3/2}}{\log t}
 \qquad(t\ge a\ge3).
\]
\end{theorem}

The principal construction maintains a gap set and a much wider interval simultaneously, on disjoint divisor supports. Both are multiplied by the same chain of proper products, which allows the full gain of the gap construction without increasing multiplicities. A Fourier estimate assigns a quantitative value to the width of the interval: several prime multipliers can collectively cover residues even where no individual one is sufficient. An adaptive inspection of at most seven primes and a gap-sensitive potential convert these facts into a certified power saving. The principal uniform bound uses four prime blocks and the complete coefficient interval supplied by a practical component. A separate seed uses the three-prime theorem and independent sparse samples of primes; it requires only $O(\sqrt y)$ primes above the cutoff $y$ and works with coefficient bound one. The odd case also admits an explicit small seed. The upper estimate instead uses a weighted divisor-in-an-interval moment. The exact computations are independent of these analytic arguments.

\section{Practical components and exact decomposition}\label{sec:components}

For sets of integers, write $A+B=\{a+b:a\in A,b\in B\}$ and $cA=\{ca:a\in A\}$. When $(m,n)=1$, each divisor of $mn$ has a unique form $de$ with $d\mid m$ and $e\mid n$. Hence
\begin{equation}\label{eq:product}
\Ssum(mn)=\sum_{e\mid n}e\,\Ssum(m).
\end{equation}
Indeed, a subset of the divisors of $mn$ is uniquely specified by independently choosing a subset of the divisors of $m$ for each $e\mid n$. In particular
$\Ssum(mp^k)=\sum_{j=0}^k p^j\Ssum(m)$ for $p\nmid m$, and symmetry follows by taking the complement of a subset: $x\in\Ssum(n)$ if and only if $\sigma(n)-x\in\Ssum(n)$.

An integer $n$ is practical if $[1,n]\subseteq\Ssum(n)$. Write $n=p_1^{e_1}\cdots p_k^{e_k}$ with increasing primes, and let $g(n)$ be the product of the longest initial segment for which each prime $p_i$ is at most one plus the divisor sum of the preceding product. The Stewart--Sierpi\'nski criterion \citep{Stewart,Sierpinski} identifies $g(n)$ with the largest practical divisor; see also \citep{PollackThompson,LargeComponent,Hughes}. If a prefix $M$ has $\Ssum(M)=[0,S]$ with $S=\sigma(M)$, adjoining $p^e$ with $p\le S+1$ preserves the initial interval: the sets
$\sum_{j=0}^e p^j[0,S]$ fill $[0,S\sigma(p^e)]$ since
$p^j\le 1+S\sum_{i<j}p^i$. This starts with $M=1$, $S=1$. At the first failure, the next prime exceeds $\sigma(M)+1$, so $\sigma(M)+1$ cannot be represented using the divisors of $n$.

In consequence every $n$ has a unique factorization $n=mr$ such that $m=g(n)$ is practical and $P^-(r)>\sigma(m)+1$, where $P^-(1)=\infty$. A practical divisor of $n$ cannot involve any prime exceeding this threshold: the smaller-prime portion of any such divisor divides $m$, and its divisor sum is at most $\sigma(m)$. Thus this factorization also identifies the largest practical divisor. By \eqref{eq:product}, with $s=\sigma(m)$,
\begin{equation}\label{eq:structure}
\Ssum(n)=\sum_{f\mid r} f[0,s],\qquad f(n)=s.
\end{equation}
The natural density of integers with practical component $m$ is
\[
\alpha_m=\frac{\rho_s}{m},\qquad
\rho_s=\prod_{p\le s+1}(1-1/p).
\]
Indeed, the integers $n$ in this class are precisely the multiples $mr$ with $P^-(r)>s+1$, so their density is $1/m$ times the density of the rough integers. This is also Corollary~1 of \citet{LargeComponent}.

For integers $s\ge1$ and $1\le a\le t$, let
\[
V_{a,t}(s)=\rho_s^{-1}
\dens\left\{r:P^-(r)>s+1,\ [a,t]\subseteq\sum_{f\mid r}f[0,s]\right\}.
\]
Define $U_t(s)=V_{t,t}(s)$. By periodicity, these conditional densities exist. For integers $1\le u<a\le t$, disjointness of the practical-component classes and the finiteness of $m\le\sigma(m)\le u$ give the exact identity
\begin{equation}\label{eq:intervaldecomp}
E(u,a,t)=\sum_{\substack{m\text{ practical}\\\sigma(m)\le u}}
\alpha_m V_{a,t}(\sigma(m)).
\end{equation}
Similarly for a single target,
\begin{equation}\label{eq:decomp}
d_t=\nu_t+\sum_{\substack{m\text{ practical}\\\sigma(m)<t}}
\alpha_m U_t(\sigma(m)),\quad
\nu_t=1-\sum_{\substack{m\text{ practical}\\\sigma(m)<t}}\alpha_m.
\end{equation}
No countable additivity of natural density is asserted. By \citet[Theorem 1 and following (3)]{LargeComponent} (see also \citealp{Hughes}),
\begin{equation}\label{eq:nu}
\nu_x=\frac{K}{\log x}
\left(1+O\left(\frac{\log\log x}{\log x}\right)\right),
\qquad K>0,
\end{equation}
with $K=ce^{-\gamma}$, where $c$ is the practical-number constant and $\gamma$ is Euler's constant. Here $\nu_x$ denotes the density with $f(n)\ge x$ for real $x$. In particular $\nu_x\to0$. Thus the finite-complement formula implies $\sum_m\alpha_m=1$ and
\[
W(s)=\sum_{\sigma(m)=s}\alpha_m,\qquad
\nu_x=\sum_{s\ge x}W(s).
\]
Here and below these sums involving $\alpha_m$ are restricted to practical $m$.

A simple finite-target excess is worth recording. For odd $t\ge3$, odd multiples of $t$ belong to $\{n:t\in\Ssum(n)\}$; for even $t\ge4$, odd multiples of $t-1$ do so by using $1+(t-1)$. Such $n$ satisfy $f(n)=1$, so $d_t-\nu_t\ge1/(2t)$ for every $t\ge3$; at $t=1,2$ equality $d_t=\nu_t$ holds. The main result provides an asymptotically much larger excess.

\section{Disjoint additive supports and multiscale renewals}\label{sec:renewal}

For a finite set $T$ of positive integers and any positive integer $h$ put $\mathcal B_h(T)=\sum_{d\in T}d[0,h]$; write $\mathcal B(T)=\mathcal B_1(T)$. The sum here and throughout is the Minkowski sum. The largest gap of a singleton is zero. In a renewal process the coefficient bound $h$ is fixed, and the supports $T_A,T_I$ are disjoint. When $h=1$ the sums use distinct divisors of the rough part. When $h=\sigma(m)$ for a practical part $m$, \eqref{eq:structure} makes every sum with coefficients bounded by $h$ a sum of distinct divisors of $n=mr$: for each rough divisor independently choose a subset of the divisors of $m$ whose sum equals its coefficient. Distinct rough divisor blocks consist of distinct divisors of $n$.

\begin{lemma}[Additive gaps]\label{lem:gaps}
If $A\subseteq\Z_{\ge0}$ contains zero, has maximum $C$ and consecutive gaps at most an integer $g\ge1$, then $A+[0,g-1]=[0,C+g-1]$. If $B$ is another finite set containing zero with gaps at most $C+g$, then $A+B$ has gaps at most $g$ and maximum $C+\max B$. If $I=[L,H]$ has width at least $g-1$, then $I+A=[L,H+C]$.
\end{lemma}
\begin{proof}
Successive translates of the integer interval $[0,g-1]$ by elements of $A$ overlap or are adjacent. The second assertion follows by translating the resulting interval by the elements of $B$, and the last by translating $I$ by elements of $A$.
\end{proof}

A state comprises an exact prime-power prefix $R$ through an inspected prime cutoff $z$, a fixed positive integer coefficient bound $h$, and two disjoint sets of divisors $T_A,T_I$ of $R$. There are a finite set $A\subseteq\mathcal B_h(T_A)$ containing zero, with maximum $C$ and gaps at most $g$, and an integer interval $I=[L,H]\subseteq\mathcal B_h(T_I)$ of width $W=H-L$. The real scale $S>z$ satisfies
\begin{equation}\label{eq:invariants}
 C/g\ge S,\quad C\le S^4,\quad 1\le g\le S,\quad W\ge Sg,\quad 0\le L\le H\le C .
\end{equation}
The gap and interval remain separately usable; the inequality $W\ge Sg$, rather than merely $W\ge g-1$, is crucial. It permits the gap size itself to contribute to the next residue construction.

If the next distinct prime $p$ of the integer satisfies $z<p\le S$ with valuation $e\ge1$, use
\[
 R'=Rp^e,\quad A'=A+pA,\quad I'=I+pI,\quad S'=Sp,\quad g'=g,\quad z'=p.
\]
The interval $I+pI$ is contiguous because $W\ge p-1$. The gap lemma gives the same gap bound for $A'$ since $pg\le C$. Both supports are replaced by their unions with their $p$-multiples, so remain disjoint. The quantities $C,W,H$ are multiplied by $1+p$, and all of \eqref{eq:invariants} follows. In particular $z'\le (S')^{1/2}$.

\subsection{Product chains and a Fourier covering lemma}
\begin{lemma}[Gap chain for products]\label{lem:chain}
Let $p_i=S^{a_i}$, $1\le i\le m$, be increasing distinct primes, with $m\ge3$, $a_1>1$, $a_{i+1}-a_i<1$, and $a_1+a_2-a_m<1$. The logarithms to base $S$ of the nonempty proper products of the $p_i$ have consecutive gaps strictly less than one. The smallest product is $p_1$ and the largest is $P=p_2\cdots p_m$.
\end{lemma}
\begin{proof}
For each $k=1,\ldots,m-1$, a chain of index sets from the $k$ smallest indices to the $k$ largest, increasing one index by one at every step, gives successive changes less than one. The difference between the smallest $(k+1)$-sum and largest $k$-sum is $d_k=\sum_{i=1}^{k+1}a_i-\sum_{i=m-k+1}^m a_i$. Its successive differences $a_{k+2}-a_{m-k}$ are nondecreasing. Thus $d_k\le\max(d_1,d_{m-2})=a_1+a_2-a_m<1$. Joining the chains proves the result.
\end{proof}

\begin{lemma}[Multiple-prime covering]\label{lem:fourier}
Fix $\omega\ge1$, and let $p=S^u$ and $q_j=S^{v_j}$, $1\le j\le k$, be increasing primes, with $u>\omega$ and $k\ge1$. Suppose their coordinates belong to fixed bounded bins on which, with a fixed positive margin,
\begin{equation}\label{eq:fourierconditions}
 v_j<u+\omega,\qquad
 \sum_{j=1}^k(\omega+u-v_j)>u-\omega.
\end{equation}
For every fixed $p$, the exceptional tuples of the $q_j$ have total reciprocal weight $o(1)$, uniformly as $S\to\infty$. Outside them, for each integer $W\ge S^\omega$,
\[
 [\lceil Wp/2\rceil,Wp]+q_k[0,\lfloor W/2\rfloor]
 \ \subseteq\ [0,W]+p[0,W]+\sum_{j=1}^k q_j[0,W],
\]
and the set on the left is a single interval of width at least $Wq_k/2-q_k$.
\end{lemma}
\begin{proof}
Set $M=\lfloor S^\omega\rfloor$, and let $Q_j$ be the upper bound for $q_j$ in its bin. Use $J_j=\lfloor Mp/(4kQ_j)\rfloor$. On $\Z/p\Z$, the normalized Fourier transform of the uniform measure on $[0,J]$, denoted $\varphi_J(h)$, satisfies
\[
 |\varphi_J(h)|\le\min(1,p/(2(J+1)\min(h,p-h))),\quad
 \sum_{h=1}^{p-1}|\varphi_J(h)|\ll p\log p/(J+1).
\]
The same bounds apply for $J=M$. For each residue class modulo $p$, the reciprocal weight of all integers (hence primes) $q_j>p$ in the allowed bin is $O(\log S/p)$ by summing a harmonic progression. Since multiplication by nonzero $h$ permutes the residues, the reciprocal-weighted sum of $|\varphi_{J_j}(hq_j)|$ is $O((\log S)^2/(J_j+1))$ (include the zero residue as well). Dropping the ordering and distinctness restrictions only enlarges the positive sum. It follows that the weighted sum over the tuples of
\[
 \sum_{h=1}^{p-1}|\varphi_M(h)|\prod_{j=1}^k|\varphi_{J_j}(hq_j)|
\]
is $O((\log S)^{2k+1}p/((M+1)\prod_j(J_j+1)))=o(1)$ by \eqref{eq:fourierconditions}, shrinking or subdividing the bins as necessary to preserve the positive margin for the upper endpoints. Markov's inequality shows that tuples for which this sum is at least one have weight $o(1)$. For every other tuple Fourier inversion gives a strictly positive convolution at every residue. Thus each residue is $c_0+\sum_j c_j q_j$ with $0\le c_0\le M$, $0\le c_j\le J_j$.

For an integer $x\in[\lceil Wp/2\rceil,Wp]$, choose a representation of its residue. Since $\sum J_jq_j\le Mp/4$ and $c_0\le M$, the remaining nonnegative multiple of $p$ has coefficient at most $W$. All $c_j\le W/4$. I may then increase the coefficient of $q_k$ by any integer up to $\lfloor W/2\rfloor$. The translates overlap or are adjacent because $q_k/p<S^{\omega-\xi}$ with some fixed $\xi>0$ and $W\ge S^\omega$. This gives the claimed interval.
\end{proof}

\subsection{A renewal using up to seven primes}
Write $Y=\log S$, $r=\log g/Y$, so $0\le r\le1$. Choose $r_0\le r$ and $\omega=1+r_0$. After a gap, suppose the next $m$ distinct primes, all of valuation one, have coordinates $a_1=u,a_2=v,\ldots,a_m=x$. Use the restrictions
\[
 1<u<3,\quad 3\le m\le7,\quad a_{i+1}-a_i<1,\quad x>u+v-1.
\]
In addition require either $u\le\omega$, or that some initial segment of the $a_2,\ldots,a_m$ satisfies \eqref{eq:fourierconditions}. In the latter case require a nonexceptional tuple for that segment. All coordinate restrictions in a renewal may be restricted to compact subregions of the strict conditions; equalities form sets of zero limiting measure.

\begin{lemma}[Wide-interval renewal]\label{lem:adaptive}
With the above restrictions and sufficiently large $S$, put $F=\{1\}\cup\{\text{nonempty proper products of the }p_i\}$ and $P=\prod_{i=2}^m p_i$. A new state with
\[
 R'=R\prod_i p_i,\quad g'=p_1g,\quad S'=SP/p_1,\quad z'=p_m
\]
exists with the same disjoint-support property. If $x<7$ (as in the rule below), then
\[
 G=\frac{\log S'-\log z'}{Y}=1+\sum_{i=2}^{m-1}a_i-u>1,\qquad
 2Y<Y'=\log S'<50Y,\quad \log z'/Y'\le7/8.
\]
\end{lemma}
\begin{proof}
Use $A'=\sum_{e\in F}eA$, $C'=C\sum_{e\in F}e$. The first addition $A+p_1A$ has gaps at most $p_1g$: after adding $[0,p_1g-1]$ to $p_1A$, the interval has width at least $p_1C$, and translating by $A$ fills the combined interval. Every following multiplier has ratio less than $S$ to its predecessor by \cref{lem:chain}, and the preceding accumulated maximum is at least the previous multiplier times $C$. Thus the gap lemma gives gaps at most $p_1g$ in $A'$. Also $C'/g'\ge S'$, and $C'\le(S')^4$ for large $S$ since $P>p_1^2$, $|F|<128$ and $(P/p_1)^4\ge P^2$. The bound $g'\le S'$ follows from $g\le S$ and $P>p_1^2$.

For the interval use copies of $I$ with multipliers from $F$. If $p_1\le S^\omega\le W$, start with $I+p_1I$, and successively add every remaining copy $eI$ in increasing order. The preceding interval width is at least $W$ times the preceding multiplier, enough for the next by the gap chain. If $u>\omega$, apply \cref{lem:fourier} to the qualifying initial segment and translate its result by the appropriate multiples of $L$. It produces a contiguous interval in the sum of the copies with multipliers $1,p_1,q_1,\ldots,q_k$ of width at least $Wq_k/2-q_k$. This already exceeds all unused multipliers at most $q_k$. The next larger multiplier is at most $q_k S^{1-\xi}$ on any of the fixed compact subregions, so it too can be added. All subsequent additions use the gap chain. In both cases the largest multiplier $P$ is added (it is not a singleton), and the resulting interval $I'$ has width at least $WP\ge S'g'$ and upper endpoint at most $H\sum_{e\in F}e\le C'$. The supports $\bigcup_{e\in F} eT_A$ and $\bigcup_{e\in F}eT_I$ are disjoint by unique factorization. The stated bounds on logarithmic coordinates follow immediately from the formulas, $a_i<x<7$, and $G>1$.
\end{proof}

\section{A gap-sensitive potential and finite rational certificate}\label{sec:potential}
Work in the independent valuation model, where the exact exponent $j$ of each prime $p$ has probability $(1-1/p)p^{-j}$. Every event determined by finitely many exact or truncated prime valuations has the corresponding natural density. For fixed target parameters, all the inspected primes in the construction below can be bounded in advance. Let $\rho=\log z/Y$, and put
\[
 \eta=92/1000,\quad \alpha=1-\eta,\quad \lambda=9/40,\quad b=\lambda\alpha\eta,
 \quad k=53/1000,\quad c=3/10.
\]
The potential is
\begin{equation}\label{eq:newpotential}
 \mathcal H(S,z,g)=Y^\alpha(1-\alpha\rho-b\rho^2)+k\min(\log g,cY)^\alpha.
\end{equation}
It is positive for $0\le\rho<1$ and at most $(1+k)Y^\alpha$. The additional term quantifies the fact that a larger gap is useful for obtaining a wider residue interval. This reward is capped so that arbitrarily large gaps cannot create an artificial gain.

The next distinct present prime has conditional probability
\[
 \frac1p\prod_{z<q<p}(1-1/q).
\]
In dense steps allow all positive valuations, using only the first power in the construction and recording the exact valuation in the prefix $R'$. Unused divisor blocks cause no problem. Thus the dense probability is exactly $1-\Delta$, where
\[
 \Delta=\prod_{z<p\le S}(1-1/p)=\rho(1+o(1))
\]
uniformly as $z\to\infty$. In renewals the primes exceed $S$ and the loss from higher valuations is $o(\rho)$ by the conditional inspection law below.

For the renewal inspection, conditional on no present prime through $S$, the limiting coordinate density of the first prime is $du/u^2$ for $u>1$, by Mertens's theorem. Conditional on a current prime of coordinate $x$, the next prime coordinate has density $x\,dy/y^2$ on $y>x$. On finitely many fixed disjoint coordinate bins these estimates are uniform: the product of absence probabilities through any cutoff $S^w$ is the ratio of logarithms with relative error tending uniformly to zero. In particular, the mass of a bin $[j/N,(j+1)/N]$ above the current prime in bin $i$ is at least $i/(j(j+1))+o(1)$. The reciprocal mass of exceptional Fourier tuples in any fixed qualifying bin pattern is $o(1)$ uniformly in the first prime. The sequential likelihoods are bounded by the products of reciprocal prime weights, so this removes only $o(1)$ from the conditional renewal expectation.

\subsection{The finite inspection}
Set $N=360$. Partition $[0,c]$ at the following multiples of $1/N$:
\[
 0,1,3,6,12,24,36,54,72,90,99,108.
\]
For $r$ between successive endpoints use the lower endpoint $r_0$ in $\omega=1+r_0$. For $r\ge c$ use $r_0=c$. Use integer $U,V,X$ for the bins of the first, second and current prime respectively. Inspect only first bins $N\le U<3N$, second bins $U+1\le V\le U+N-1$, and later bins that strictly increase by at most $N-1$. Put
\[
 B=U+V+2-N,\qquad H_*=B+N,\qquad O=N(1+r_0).
\]
Only accept bins $X\le H_*$; thus all coordinates are less than $7$ (the greatest $U,V$ are $1079,1438$ at $N=360$). The inspection is ready when either $U+1\le O$, or for $m$ primes currently inspected,
\begin{equation}\label{eq:ready}
 X+1\le U+O,\qquad
 (O+U-V-1)+(m-2)(O+U-X-1)\ge U+1-O.
\end{equation}
The second test bounds the left side of \eqref{eq:fourierconditions} from below by using the upper bin endpoint of the latest prime for all but the first of the $m-1$ candidates. Strict inequalities hold in the interior of bins. Once ready, stay ready, even when a later prime is outside the range used in the original residue test. Stop successfully when ready, $m\ge3$ and $X\ge B$. Stop unsuccessfully at a disallowed bin, at seven primes without success, or when readiness is impossible because $X+1>U+O$ and the state is not already ready. In particular, if no next present prime is found through the upper boundary of the permitted bins, the inspection fails; no unbounded prime search is needed. The last rejection is optional; it only discards some outcomes. At success $x>u+v-1$ by the definition of $B$. For the analysis of Fourier exceptions, trim each of the finitely many bins at its endpoints by an arbitrarily small fixed amount. This leaves all product-chain and residue inequalities with fixed strict margins, losing arbitrarily little limiting mass.

For a renewal with terminal coordinates $G,x$ as in \cref{lem:adaptive}, its normalized potential is
\begin{equation}\label{eq:reward}
 R(G,x,r,u)=(G+x)^{-\eta}\left(G+\eta x-\frac{b x^2}{G+x}\right)
 +k\min(r+u,c(G+x))^\alpha.
\end{equation}
The first term is increasing in $G,x$. Its derivative in $G$ is at least $\alpha(G+x)^{-\eta}$, and its derivative in $x$ is
\[
 x(G+x)^{-1-\eta}\left(\alpha\eta-2b+b(1+\eta)\frac{x}{G+x}\right)\ge0.
\]
In particular the first derivative is greater than $0.55$ throughout the renewal range $G+x<50$. At a terminal bin with $m$ primes, lower bounds are
\[
 G_0=\frac{N+(m-2)V-U-1}{N},\qquad x_0=X/N,\qquad u_0=U/N.
\]
If $m\ge4$ and the preceding bin was $X_-$, the bound on $G$ improves by $(X_--V)/N$. Therefore in addition to the reward evaluated at the lower endpoints it is legitimate to credit $0.55(X_--V)/N$ on a successful step terminating immediately after such a preceding bin. This correction is counted only once, on that step.

\begin{lemma}[Rational renewal certificate]\label{lem:numeric}
For each interval of $r$ above, the limiting expected normalized reward conditional on a gap, assigning zero to rejected outcomes, exceeds
\begin{equation}\label{eq:certificatecondition}
 \eta-\frac{17}{80}\alpha\eta+k\min(r,c)^\alpha
\end{equation}
by a fixed positive margin.
\end{lemma}
\begin{proof}
The first two bin probabilities together are at least $N/((U+1)V(V+1))$ in the limiting law. Indeed the integral for the first bin is $N/(U(U+1))$, and the conditional lower bound for the next bin is $U/(V(V+1))$. For each subsequent transition from $X$ to $J$ use $X/(J(J+1))$. For fixed $U,V,r_0$, let $F_m(X,e)$ be the resulting lower bound on the conditional terminal reward, where $e\in\{0,1\}$ records whether the inspection is ready. Let $\mathcal R(J,m+1)$ denote the readiness test \eqref{eq:ready} (including the direct test $U+1\le O$), and set $e_J=e\vee\mathcal R(J,m+1)$. A successful state has reward \eqref{eq:reward} at $(G_0,x_0,r_0)$ with $u=u_0$; a rejected state has reward zero. At a continuing state the recursion before rounding is
\[
 F_m(X,e)=\sum_{J=X+1}^{\min(H_*,X+N-1)}
 \frac{X}{J(J+1)}\left(F_{m+1}(J,e_J)+\Gamma_m(X,J,e_J)\right),
\]
where $\Gamma_m(X,J,e_J)=0.55(X-V)/N$ if $m\ge3$, $J\ge B$ and $e_J=1$, and is zero otherwise. The correction thus applies only to a successful terminal transition. The first pair contributes $NF_2(V,\mathcal R(V,2))/((U+1)V(V+1))$. All terms are nonnegative. The implementation uses cumulative sums for each transition range and rounds nonnegative rewards and quotients downward to multiples of $10^{-14}$. The rational Taylor lower bound and backward recursion in Appendix~\ref{app:cert} give the following lower numerators $10^{14}J$ for the conditional reward; the last column gives a conservative lower bound after subtracting the maximum old bonus on the interval.
\begin{center}
\small
\begin{tabular}{r r r}
\toprule
$Nr_0$ & $10^{14}J$ & $J-k\min(r_1,c)^\alpha$ (lower)\\
\midrule
0&7481648444826&0.074563\\
1&7518188157074&0.074495\\
3&7589446780923&0.074607\\
6&7691925847465&0.074503\\
12&7881912548822&0.074286\\
24&8208277504154&0.075532\\
36&8473658134316&0.075270\\
54&8780199283683&0.075510\\
72&9001704739088&0.074964\\
90&9159892816779&0.075185\\
99&9220575322441&0.074443\\
108&9271294232285&0.074950\\
\bottomrule
\end{tabular}
\end{center}
Here $r_1$ is the next endpoint, or $c$ in the last row. The exact comparisons are rational power comparisons: $(J-\eta+(17/80)\alpha\eta)/k>0$, and its 250th power exceeds $\min(r_1,c)^{227}$. The appendix gives the integer computation, including the stronger comparisons with $J-1/30000$ in place of $J$. Since $\eta-0.2125\alpha\eta=0.0742486$, the certified margin exceeds $1/30000$ on every row. Uniformity follows from the finite partition and fixed positive slack; the compact trimming and exceptional mass losses can be chosen smaller than that slack.
\end{proof}

\subsection{The dense-step surplus and stopping}
\begin{lemma}[One-step potential inequality]\label{lem:potential}
At every state with sufficiently large $z$ and $\rho\le7/8$, the conditional expectation of the potential after an ordinary dense step or a successful renewal, with failed extensions assigned zero, is at least the starting potential.
\end{lemma}
\begin{proof}
A dense step with $x=\log p/Y$ has normalized first-term reward
\[
 D_h(x)=(1+x)^{-\eta}(1+\eta x)-\frac{b x^2}{(1+x)^{1+\eta}}.
\]
The derivative of the first expression before subtraction is $\alpha\eta x/(1+x)^{1+\eta}$. Consequently
\[
 \frac{D_h(x)-1}{\alpha\eta x^2}
 =\int_0^1\frac{t\,dt}{(1+tx)^{1+\eta}}-\frac{\lambda}{(1+x)^{1+\eta}}.
\]
To retain more of the dense-step surplus, partition $[0,1]$ in the variable $t$ into ten equal cells. For cell $[a_j,b_j]$ let
\[
 w_j=\frac{b_j^2-a_j^2}{2},\qquad
 \tau_j=\frac{b_j^3-a_j^3}{3w_j}.
\]
Jensen's inequality on each cell with measure $t\,dt$ supplies the lower bound $\sum_j w_j(1+\tau_j x)^{-1-\eta}$ for the integral. The inequalities, valid for $0\le z,x\le1$ and $0.09\le\eta\le0.1$,
\[
 (1+z)^{-\eta}\ge 1-\tfrac1{10}(z-z^2/2+z^3/3),
 \qquad (1+x)^{-\eta}\le 1-\tfrac9{100}\frac{x}{1+x}
\]
follow respectively from the alternating logarithm series and the weighted geometric-arithmetic mean inequality applied to $1,(1+x)^{-1}$. Thus the quotient above is at least
\begin{equation}\label{eq:densefunction}
 f(x)=\sum_j \frac{w_j[1-(\tau_j x-(\tau_j x)^2/2+(\tau_j x)^3/3)/10]}{1+\tau_j x}
 -\frac{\lambda}{1+x}\left(1-\frac{9x}{100(1+x)}\right).
\end{equation}
The first sum is decreasing, as is the positive term being subtracted. These facts give rational lower bounds on each cell in $x$ by evaluating the first sum at its right endpoint and the second term at its left endpoint. The exact lower sums in Appendix~\ref{app:cert} certify
\begin{equation}\label{eq:densecert}
 f(x)>0,\qquad
 \lambda\rho+\int_\rho^1 f(x)\,dx>\frac{17}{80}
 \qquad (0\le x,\rho\le1).
\end{equation}
On each full cell above $\rho$, the prime law, divided by $\rho$, converges to the density $dx/x^2$; this follows by Mertens at its endpoints and by subdividing for the continuous integrand $x^2 f(x)$. Discard the cell containing $\rho$ and use its left endpoint in $\lambda\rho$; the strict lower sums still prove \eqref{eq:densecert}. This finite-cell argument is uniform even for $\rho\to0$, as all the retained cells start at positive fixed coordinates (when $\rho=0$ one can omit the first cell). Thus the dense contribution is at least
\[
 Y^\alpha\left[(1-\Delta)\bigl(1+k\min(r,c)^\alpha\bigr)
 +\rho\alpha\eta\left(\int_\rho^1 f(x)\,dx-o(1)\right)\right]
\]
if the integral is read as the finite lower-cell approximation just described. The bonus does not decrease in a dense step, since both $\log g$ and $cY$ are nondecreasing. The renewal contribution is at least $Y^\alpha\Delta$ times the right side of \eqref{eq:certificatecondition} plus a fixed positive margin, after allowing for trimming and asymptotic errors. Use $\Delta=\rho(1+o(1))$ and \eqref{eq:densecert}. The combined reward is at least
\[
 Y^\alpha(1-\alpha\rho-b\rho^2+k\min(r,c)^\alpha),
\]
as required; the uniform strict margins absorb all $o(\rho)$ errors.
\end{proof}

\begin{lemma}[Hitting a logarithmic scale]\label{lem:hitting}
Start from a state at sufficiently large cutoff with $\rho\le7/8$ and $Y_0<T$. Inspect until first reaching $\log S\ge T$, stopping on failure. The probability of a hit is at least
\[
 \frac{\mathcal H(S_0,z_0,g_0)}{(1+k)(50T)^\alpha}.
\]
Each hitting state has $T\le\log S<50T$ and cutoff ratio at most $7/8$.
\end{lemma}
\begin{proof}
After a hit keep the potential constant, and after failure assign zero. Every successful dense step adds at least $\log2$ to $Y$, and every renewal more than doubles it. Before a hit, each prime inspected is at most $\exp(7T)$; in particular each step, including failures, is decidable by a bounded prime inspection. Thus the stopping procedure has a deterministic finite bound on the number of steps. Iterating \cref{lem:potential} over the levels gives an expected terminal potential no smaller than the initial potential. At a hit it is at most $(1+k)(50T)^\alpha$. The overshoot and cutoff assertions were proved above. Each inspection describes disjoint prefix events; all the probability estimates apply to the independent valuation model and to its finite target representation events.
\end{proof}

\section{The terminal extension}\label{sec:terminal}
A positive integer $b$ is $y$-dense when consecutive positive divisors have ratio at most $y$. A squarefree integer $b$ with increasing prime factors $p_1,\ldots,p_k$ is $y$-dense only if $p_i\le y\prod_{m<i}p_m$: otherwise the preceding product and the next prime are consecutive divisors with ratio greater than $y$. Write $D'(x,y,z)$ for the number of squarefree $y$-dense integers $b\le x$ with $P^-(b)>z$, where $P^-(1)=\infty$. The lower bound of \citet[Theorem 1]{Saias} is
\begin{equation}\label{eq:saias}
D'(x,y,z)\gg\frac{x}{\log x}\frac{\log(y/z)}{\log z},
\end{equation}
uniformly for $x\ge y\ge z+z^{0.535}\ge3$, $x\ge z^5$, and $y$ sufficiently large. This is used only for the terminal part of the proof.

\begin{lemma}[Reaching the target interval]\label{lem:terminal}
Suppose disjoint supports with a gap set and interval satisfy $C/g\ge S$, $H-L\ge g-1$, and $S>z$. Assume that the state has scale $S$ and inspected cutoff $z$ sufficiently large with $\log z/\log S\le1-\xi$ for a fixed $\xi>0$, $S\le t^{1/10}$ and interval left endpoint $L\le a\le t$. Conditional on this state, with probability
\[
\gg\frac{\log S}{\log t}
\]
there is a squarefree $S$-dense divisor $b>t$ of the uninspected cofactor for which $[a,t]\subseteq I+A_b$. Every rough divisor block has coefficient at most $h$. In particular, when $h=1$ each divisor is used at most once; when $h=\sigma(m)$ the representation uses distinct divisors of $n=mr$ by \eqref{eq:structure}.
\end{lemma}
\begin{proof}
For each squarefree $S$-dense $b$ with $P^-(b)>z$ and $t<b\le t^3$, impose the exact prefix event that the remaining cofactor is $bw$ with $P^-(w)>Sb$. Its conditional probability is
\[
\frac1b\prod_{z<p\le Sb}(1-1/p)\gg\frac{\log z}{b\log t}
\]
by Mertens's theorem, since $S\le t^{1/10}$ and $b\le t^3$. The events for different $b$ are disjoint: two such prefixes of the same cofactor would be nested, and the first prime factor of the larger not dividing the smaller would exceed $S$ times the smaller, contrary to the necessary dense-divisor criterion. Each uses finitely many exact valuations.

For $t^2\le x\le t^3$ the hypotheses of \eqref{eq:saias} hold: $S\ge z^{1/(1-\xi)}$, $x\ge z^5$, and all parameters are sufficiently large. Since $D'(t,S,z)\le t$ and $\log(S/z)/\log z\ge\xi/(1-\xi)$, partial summation gives
\begin{align*}
\sum_b\frac1b&\ge\int_{t^2}^{t^3}\frac{D'(x,S,z)-D'(t,S,z)}{x^2}\,dx\\
&\gg\frac{\log(S/z)}{\log z}.
\end{align*}
The sum of the prefix probabilities is therefore $\gg \log(S/z)/\log t\gg\log S/\log t$. Let $A_b=\sum_{e\mid b} eA$. The dense-divisor criterion propagates the gap bound at each prime of $b$, using $A\mapsto A+pA$ and $S\mapsto Sp$ while keeping $I$ fixed. Hence $I+A_b=[L,H+C\sigma(b)]$, containing $[a,t]$ since $b>t$ and $C\ge1$. The interval support remains disjoint from the multiplied gap support by unique factorization, as the old gap and interval supports were disjoint.
\end{proof}

\section{Component seeds and proof of the lower bounds}\label{sec:iteration}
\subsection{An explicit odd seed}\label{sec:oddseed}
Take $R_0=3^2\cdot5\cdot7\cdot11\cdot13\cdot17\cdot19\cdot23$, $z_0=23$, $S_0=128$ and the disjoint divisor supports
\begin{align*}
 T_I={}&\{1,3,5,7,9,15,19,23,35,45,55,63,69,85,95,105,117,133,153,165,187,207\},\\
 T_A={}&\{11,13,17,21,33,39,51,57,65,77,91,99,115,119,143,161,171,195,209\}.
\end{align*}
The subset sums of $\{1,3,5,7,9\}$ include $[3,22]$. Each subsequent element of $T_I$ is at most one plus the accumulated width. Thus $I=[3,1593]\subseteq\mathcal B(T_I)$. Every element of $T_A$ in ascending order is at most the sum of its predecessors plus 11. Hence $A=\mathcal B(T_A)$ has maximum $1687$ and gaps at most $g=11$. All of \eqref{eq:invariants} holds, including $W=1590\ge128\cdot11$ and $H\le C$. Prescribing the exact valuations in $R_0$ through $23$, including zero at 2, has positive natural density.

\subsection{A quantitative sparse seed above a prime cutoff}
\begin{lemma}[Sparse rough wide-interval seed]\label{lem:roughseed}
For every real $y\ge2$ there is an integer $X\asymp y(\log(2y))^2$, with absolute comparison constants, and a squarefree $R_0$ all of whose prime factors lie in $(y,1.1X)$. With $z_0=P^+(R_0)$ there is a scale $S_0$ with $\log S_0\asymp\log(2y)$ such that
\[
 \log R_0\ll\sqrt y\log(2y),\qquad X< z_0<1.1X,
 \qquad \frac{\log z_0}{\log S_0}\le\frac58.
\]
There are disjoint supports among the divisors of $R_0$ giving a state satisfying \eqref{eq:invariants}. The minimum allowed value of $X$ may be taken to be any sufficiently large absolute constant fixed in advance.
\end{lemma}
\begin{proof}
Put $q=\max(y,Q_0)$, where $Q_0$ is a sufficiently large absolute constant fixed in advance. Thus $q\asymp y$ with absolute comparison constants. Choose an odd prime $p_0\in(y,2y)$ by Bertrand's postulate. I first construct a sparse set of primes that contains two disjoint copies of a three-prime basis on $[X/10,X]$ for odd targets, with $p_0$ reserved. The quantitative three-prime theorem of Vinogradov (see \citealp{Davenport}) gives $\gg X^2/(\log X)^3$ ordered triples of primes summing to each odd $n\in[X/10,X]$ for all sufficiently large $X$, uniformly in $n$. Indeed the singular series for odd $n$ has a positive absolute lower bound. Triples involving a repeated prime, $p_0$, or a prime at most $y$ total $O((\pi(y)+1)X)$: after fixing or equating one summand there are at most $O(X)$ possibilities. Since $\pi(y)\ll y/\log(2y)$, one can take $X\asymp q(\log(2q))^2$ with absolute comparison constants such that
\[
 X\ge100q,\qquad (\pi(y)+1)X\le c_0 X^2/(\log X)^3.
\]
Here $c_0>0$ is a sufficiently small absolute constant relative to the three-prime lower bound and the exclusion estimate; increase the absolute comparison constant in $X$, using $\pi(y)\le\pi(q)$ and $\log X\sim\log q$ as $q\to\infty$. There remain at least $cX^2/(\log X)^3$ unordered triples of distinct eligible primes for every target, with an absolute $c>0$.

For a fixed odd target, let $\mathcal T_n$ be its family of unordered triples. If two distinct triples share two primes they share the third as well, so intersecting distinct triples share exactly one prime. Moreover every prime occurs in at most $O(X)$ of the triples. In a single Bernoulli sample each eligible prime is chosen independently with probability $\theta=X^{-2/3}\log X$. Let $Z_n$ be the number of triples entirely chosen. With $T_n=|\mathcal T_n|$,
\[
 \mu_n=\mathbb E Z_n=T_n\theta^3\gg1,
 \qquad
 \operatorname{Var}(Z_n)\le \mu_n+O(T_n X\theta^5).
\]
The diagonal contribution to the variance is at most $\mu_n$; disjoint pairs are independent; intersecting pairs number $O(T_nX)$ and their joint probability is $\theta^5$. Consequently
\[
 \frac{\operatorname{Var}(Z_n)}{\mu_n^2}
 \ll 1+\frac{X}{T_n\theta}
 \ll 1+X^{-1/3}(\log X)^2\ll1 .
\]
By Cauchy--Schwarz, $\Pr(Z_n>0)\ge\mu_n^2/\mathbb E Z_n^2\ge c_*>0$ uniformly in the target.

Take $J=\lceil K\log X\rceil$ independent samples for each of two colors, and let $P_R,P_B$ be the respective unions. Take $K$ absolute and large enough that $(1-c_*)^J\le X^{-3}$. A union bound over the targets and both colors shows that, with probability $1-O(X^{-2})$, both unions contain a triple for every odd target. The two unions are independent. Each eligible prime occurs in one union with probability at most $J\theta$, so
\[
 \mathbb E|P_R\cap P_B|\le\pi(X)(J\theta)^2
 \ll X^{-1/3}(\log X)^3=o(1).
\]
Also
\[
 \mathbb E(|P_R|+|P_B|)\le2\pi(X)J\theta
 \ll X^{1/3}\log X=o(\sqrt q).
\]
Markov's inequality and the union bound show that some choice has disjoint colors, the desired triple representations for all targets, and $|P_R|+|P_B|\le\sqrt q$. Fix such a choice and put $P_I=P_R\cup P_B\cup\{p_0\}$.

Let $o_-,o_+$ be the least and greatest odd integers in $[X/10,X]$. Every even integer in $[2o_-,2o_+]$ is a sum of two members of this odd progression; choosing the red representation of one and the blue representation of the other gives six distinct primes. Adding $p_0$ represents every odd integer in $[2o_-+p_0,2o_++p_0]$ with seven distinct primes. Since $p_0<2y\le X/50$, this supplies all integers in
\[
 I_0=[\lceil X/4\rceil,\lfloor19X/10\rfloor]
 \subseteq\mathcal B(P_I)
\]
for sufficiently large $X$.

Independently choose a pool $P_A$ of $\lceil10\sqrt q\rceil$ primes in $(q,2q]$; the prime number theorem ensures enough primes. It need not be disjoint from $P_I$. Choose three more distinct primes $p_1,p_2,p_3\in(X,1.1X)$. Let $R_0$ have precisely the primes in $P_I\cup P_A\cup\{p_1,p_2,p_3\}$, all with valuation one. Its number of prime factors is $O(\sqrt q)$, giving $\log R_0\ll\sqrt q\log X\ll\sqrt y\log(2y)$.

Take $T_I$ to consist of each prime in $P_I$ multiplied by every squarefree product of the three new primes. The interval width of $I_0$ is $(1.65+o(1))X$, exceeding all three new primes. Successively adding the multiples preserves an interval $I$ and multiplies its width by $(1+p_i)$ at each step. Thus $W\ge X^4$ and $H\ll X^4$. Take $T_A$ to be the pair and triple products of distinct primes in $P_A$. These supports are disjoint by unique factorization: every element of $T_A$ has two or three primes at most $X$ and none above $X$, whereas every element of $T_I$ has exactly one prime at most $X$.

Use $g=\lceil4q^2\rceil$, $S_0=g$, $A=\mathcal B(T_A)$, and $C=\max A$. All pair products are at most $g$; their total is at least
\[
 \binom{\lceil10\sqrt q\rceil}{2}q^2>8q^3
\]
for large $q$. Append every triple product, each at most $8q^3$, preserving the gap bound by \cref{lem:gaps}. The size and range of $P_A$ give $C\asymp q^{9/2}$. Thus $C/g\ge S_0$, $C\le S_0^4$, and $g\le S_0$. Also $X\asymp q(\log(2q))^2$, so $W\ge X^4\ge S_0g$ for sufficiently large $q$, and $H\ll X^4=o(q^{9/2})$, giving $H\le C$. This is the reason for choosing the gap-support primes immediately above the rough cutoff, rather than near $X$. Finally $z_0$ is the greatest of the three new primes, so $X<z_0<1.1X$ and $\log z_0/\log S_0\le5/8$ for large $q$. In particular $S_0>2z_0$. The fixed lower cutoff $Q_0$ may be taken sufficiently large for all these estimates and for the renewal and terminal estimates.
\end{proof}

\subsection{A four-prime seed using the practical coefficient interval}
\begin{lemma}[Four-prime component seed]\label{lem:blockseed}
Let $s=y-1$ with $y$ a sufficiently large integer, and use coefficient bound $h=s$. Prescribe exactly one prime of valuation one in each of the intervals
\[
 (1.05y,1.10y),\quad(1.40y,1.45y),\quad
 (1.50y,1.55y),\quad(1.70y,1.75y)
\]
and no other primes in $(y,2y]$. For every such prescription, writing these primes as $p,q,r,\ell$ respectively, there is a state with $R_0=pqr\ell$, $S_0=y^2$, $z_0=2y$, $g=2y$, and coefficient bound $s$ satisfying \eqref{eq:invariants}. The inspected cutoff ratio is at most $5/8$ for large $y$.
\end{lemma}
\begin{proof}
Consider $[0,s]+p[0,s]+q[0,s]$. For each integer $1\le k\le s$, restricting the sum of the coefficients of $p,q$ to equal $k$ gives the interval $[kp,kq+s]$: the translates of $[0,s]$ are spaced by $q-p\le s+1$. Consecutive such intervals overlap or touch, since
\[
 kq+s-(k+1)p=k(q-p)+s-p\ge0
\]
for large $y$, by $q-p>0.30y$ and $p<1.10y$.
Thus take $I_0=[p,sq+s]$. Its width is at least $(1.40-o(1))y^2$. The interval $I=I_0+rI_0$ is contiguous because that width exceeds $r-1$. Its width is at least $(2.10-o(1))y^3>2y^3$ and its upper endpoint is at most $(1.45\cdot1.55+o(1))y^3<3y^3$. Its support is
\[
 T_I=\{1,p,q,r,pr,qr\}.
\]
For the gap set take $T_A=\{\ell,pq,p\ell,q\ell,r\ell\}$, disjoint from $T_I$ by unique factorization. The block $\ell[0,s]$ has gaps at most $2y$ and maximum $s\ell>(1.70-o(1))y^2$. Since $pq<1.10\cdot1.45y^2<1.60y^2$, the block $pq[0,s]$ can be appended while preserving the gap bound $2y$ by \cref{lem:gaps}. The resulting maximum is $\gg y^3$, exceeding all the other three multipliers, which can then be appended with the same gap bound. With $A=\mathcal B_s(T_A)$ its maximum satisfies
\[
 C=s(\ell+pq+p\ell+q\ell+r\ell)
 \ge (1.05\cdot1.40+1.05\cdot1.70+
       1.40\cdot1.70+1.50\cdot1.70-o(1))y^3
 > 3y^3 .
\]
In fact $C>8y^3$ for large $y$, and $C\ll y^3$. Hence $C/g\ge S_0$, $C\le S_0^4$, $g\le S_0$, $W\ge S_0g$, and $H\le C$. Also $z_0=2y<S_0$ and $\log z_0/\log S_0\le5/8$. This proves all claims.
\end{proof}

\subsection{Combining the hitting and terminal estimates}
For a practical $m$ set $y=\sigma(m)+1$ and choose the sparse seed from \cref{lem:roughseed}, with $X$ large enough for \cref{lem:hitting,lem:terminal}. Prescribe $n=mR_0w$, $P^-(w)>z_0$. This event is contained in the class $g(n)=m$ and has natural density exactly
\[
 \frac{1}{mR_0}\prod_{p\le z_0}(1-1/p)
 \gg \frac{\exp(-K_1\sqrt y\log(2y))}{m\log(2y)}
\]
for an absolute $K_1$, by Mertens's theorem and the bound on $\log R_0$. Conditional on it, the uninspected prime valuations are independent with the original geometric laws. Every sum of distinct divisors of the rough part is also a sum of distinct divisors of $n$.

Choose $T=(\log a)/500$. Since $X\asymp y(\log(2y))^2$, an absolute $C_0$ can be chosen so that $a\ge(2y)^{C_0}$ implies $Y_0=\log S_0<T$. The initial potential is $\gg (\log(2y))^\alpha$ uniformly, since $\rho_0\le5/8$. By \cref{lem:hitting} the probability of a hit conditional on the seed is $\gg(\log(2y)/\log a)^\alpha$, and all hitting states satisfy
\[
 a^{1/500}\le S<a^{1/10},\qquad L\le C\le S^4<a.
\]
The terminal extension represents $[a,t]$ with additional conditional probability $\gg\log a/\log t$. Multiplying the three estimates proves the lower bound
\[
 \dens\{n:g(n)=m,\ [a,t]\subseteq\Ssum(n/m)\}
 \gg \frac{\exp(-K_1\sqrt y\log(2y))}{m\log t}
       \left(\frac{\log a}{\log(2y)}\right)^\eta .
\]
This proves \eqref{eq:roughuniform}. The construction uses only finitely inspected primes bounded in terms of the parameters (unrestricted higher powers in ordinary dense steps may be ignored). All target events determine finite valuation conditions, so the probability lower estimates give the claimed natural densities.

For the unrestricted component estimate, first take $y$ sufficiently large for \cref{lem:blockseed} and the analytic thresholds. Prescribe the four-prime pattern of that lemma in the rough cofactor of $n=mw$. All choices of the four primes give mutually disjoint exact valuation events through $2y$. Writing $J_i$ for the four disjoint prime intervals, the density of their union is
\[
 \frac1m\prod_{p\le2y}(1-1/p)
 \prod_{i=1}^4\left(\sum_{p\in J_i}\frac1p\right)
 \gg \frac{1}{m(\log(2y))^5}.
\]
Each reciprocal-prime sum is $\asymp1/\log y$ by the prime number theorem on its fixed relative interval; the product over primes is estimated by Mertens. There is no requirement that later primes be absent. At each of these states $Y_0=2\log y$ and $\rho_0\le5/8$, so the hitting probability is $\gg(\log(2y)/\log a)^\alpha$ if $a\ge(2y)^{C_0}$ with $C_0$ sufficiently large. The same terminal estimate gives $\gg\log a/\log t$ conditional on a hit. Here the block coefficient bound is $s$, and \eqref{eq:structure} guarantees actual distinct divisor representations of $n$ despite this larger bound in the rough blocks. Multiplying the three factors gives \eqref{eq:mainuniform}, because $5-\alpha=4+\eta$. For the finitely many $y$ below the absolute threshold, the rough-cofactor bound already proved implies \eqref{eq:mainuniform} after decreasing the absolute constant and increasing $C_0$ if necessary. Thus \cref{thm:main,thm:rough} hold with absolute constants uniformly in all practical $m$.

For the explicit odd seed, first bootstrap to a fixed sufficiently large cutoff. From $S>2z$, Bertrand's postulate gives a prime $z<p<2z$. Prescribe it as the next present prime of valuation one and use the ordinary dense step. This preserves $S>2z$, gives $\rho\le1/2$, and preserves the disjoint-support invariants. Finitely many such choices give the required cutoff, with an absolute positive initial probability.

The hitting and terminal argument applied to this fixed enlarged seed proves the result for sufficiently large $a$ with an absolute constant, since the seed is fixed. To cover $3\le a$ below this threshold, begin with the unbootstrapped explicit seed. Bootstrap by the same fixed sequence of ordinary primes, but apply the gap-set extension alone, leaving $I=[3,1593]$ unchanged; the original gap bound, disjointness, and the terminal conditions persist, even though the stronger width condition is no longer needed. For all sufficiently large $t$ the terminal estimate gives $\gg 1/\log t$ for $[3,t]$. The finitely many remaining pairs have positive density by containment in one of these larger represented intervals. Decreasing the absolute constant handles them all. Finally every odd integer has $f(n)=1$, and every even integer represents 2 as a divisor, so the odd class is exactly the one counted by $E(1,a,t)$. This proves \cref{thm:odd}.

\section{A uniform upper bound for interval densities}\label{sec:upper}
I use the general prefix counting estimate of \citet[Proposition 1]{PW}. For $b\ge1$, let $\mathcal P_b$ be the integers whose canonical prime-power prefixes satisfy
\[
p_j\le b\left(\sigma(p_1^{e_1}\cdots p_{j-1}^{e_{j-1}})+1\right).
\]
This is their set $\mathcal B_{b\theta}$ for $\theta(n)=\sigma(n)+1$. The hypothesis $\theta(n)\ll n\ell(n)$ of their proposition holds (their function $\ell(n)=\exp(\log n/(\log_2 n\log_3^3 n))$ eventually exceeds $\log\log n$, and $\sigma(n)\ll n\log\log(3n)$). The estimate states, uniformly for $b\ge1$, $x,y\ge2$,
\begin{equation}\label{eq:PW}
\#\{m\le x:m\in\mathcal P_b,\ P^+(m)\le y\}
\ll \frac{x\log(2b)}{\log x}\exp\left(-\frac{\log x}{3\log y}\right).
\end{equation}
The fixed function $\theta$ does not depend on $b$.

\begin{lemma}[A weighted prefix estimate]\label{lem:upperweight}
For real $X\ge2$, $b\ge1$,
\[
\sum_{\substack{m\ge X\\m\in\mathcal P_b}}\frac{1}{m\log P^+(m)}\ll\frac{\log(2b)}{\log X}.
\]
\end{lemma}
\begin{proof}
For a block $x\le m<2x$ with $x\ge2$, let $B_x(y)$ count its members of $\mathcal P_b$ with $P^+(m)\le y$. Using \eqref{eq:PW} at $2x$ gives
\[
B_x(y)\ll \frac{x\log(2b)}{\log x}\exp\left(-\frac{\log x}{3\log y}\right).
\]
By partial summation over $P^+(m)$,
\begin{align*}
\sum_{\substack{x\le m<2x\\m\in\mathcal P_b}}\frac{1}{m\log P^+(m)}
&\le\frac1x\left(\frac{B_x(2x)}{\log(2x)}+\int_2^{2x}\frac{B_x(y)}{y(\log y)^2}\,dy\right)\\
&\ll\frac{\log(2b)}{(\log x)^2}.
\end{align*}
For the integral substitute $w=\log x/\log y$. The required integral of the exponential factor is $O(1/\log x)$. Summing the last bound over $x=2^jX$ for $j\ge0$ proves the lemma by comparison with the integral of $(\log X+j\log2)^{-2}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:upper}]
Suppose $[a,t]\subseteq\Ssum(n)$. Order the prime factors of $n$ with multiplicity nondecreasingly, and take the first prefix $m$ whose product is at least $t^{1/3}$. Such a prefix exists because $\sigma(n)\ge t$ and $\sigma(n)\le n^2$. Before crossing this threshold, every preceding prefix $M<t^{1/3}$ satisfies $\sigma(M)\le M^2<t$.

If the next prime $p$ differs from the preceding prime, divisors of $n$ smaller than $p$ must divide $M$. Were $p>\max(a,\sigma(M)+1)$, the integer $x=\max(a,\sigma(M)+1)$ in $[a,t]$ would be unrepresentable: it exceeds the sum of those smaller divisors and is itself smaller than $p$. Thus each next distinct prime through the crossing satisfies $p\le\max(a,\sigma(M)+1)\le a(\sigma(M)+1)$. A repeated prime poses no constraint, and is itself at most $M$. Hence $m\in\mathcal P_a$, and the crossing gives $t^{1/3}\le m\le t^{4/3}$ (the last prime is at most $t$). The quotient $n/m$ has no prime factor less than $P^+(m)$, allowing a repetition of that last prime. The density of integers having this prefix is
\[
\frac1m\prod_{p<P^+(m)}(1-1/p)\ll\frac{1}{m\log P^+(m)}.
\]
Taking the union over a finite set of possible prefixes, and applying \cref{lem:upperweight} with $X=t^{1/3}$, gives $D(a,t)\ll\log(2a)/\log t$ for large $t$. The other upper bound is $D(a,t)\le d_t$ and \eqref{eq:known}. For fixed $a$, $D(a,t)\ge\nu_t\asymp1/\log t$; for fixed $a\ge3$, \cref{thm:odd} supplies the lower bound for $E(1,a,t)$. This completes the proof. If $a=1$ or $2$ and $t\ge2$, an odd integer cannot represent 2, so the condition $a\ge3$ in the odd statement is sharp.
\end{proof}

\subsection{A two-scale bound for moving intervals}
The prefix estimate can be combined with representation at a smaller scale. This improves the upper bound in the intermediate regime, without any new hypothesis on $d_a$.

\begin{lemma}[Continuation from a prescribed smooth part]\label{lem:continuation}
Let $2\le b\le t$ and prescribe the exact part $M$ supported on primes at most $b$. For $1\le a\le b$, the conditional probability of $[a,t]\subseteq\Ssum(n)$ is at most
\[
\min\left(1,C_0\frac{\log(2bM)}{\log t}\right)
\]
with an absolute constant $C_0$.
\end{lemma}
\begin{proof}
The independent valuation model makes the remaining factor a random $b$-rough integer, independently of $M$. If $M\ge t^{1/6}$, the estimate follows from probability at most one, after enlarging $C_0$. Otherwise take the first prime-factor prefix of $n$ crossing $t^{1/3}$, in increasing order with multiplicities. The proof of \cref{thm:upper} shows that every new distinct prime in it satisfies $p\le\max(a,\sigma(N)+1)$ where $N$ is the preceding prefix. Since $M<t^{1/6}$, the crossing prefix consists of $M$ and a nontrivial rough prefix $m$ of product at least $t^{1/6}$. Write $c=\max(b,\sigma(M)+1)$. The multiplicative formula for $\sigma$ gives $m\in\mathcal P_c$: if its next distinct prime follows rough prefix $U$, then $p\le\max(a,\sigma(M)\sigma(U)+1)\le c(\sigma(U)+1)$.

For a random $b$-rough integer, the probability of possessing a prefix in $\mathcal P_c$ crossing $X=t^{1/6}$ is at most the corresponding unconditioned probability. To prove this comparison, couple the rough prime indicators and valuations to those of a random integer by independently adjoining all the prime powers at most $b$. The property of possessing such a prefix is preserved by this operation, since every inserted prime is at most $b\le c$, and enlarging a preceding product only increases its divisor sum. A first crossing prefix can be taken in the resulting integer as well; truncation of a last prime power preserves membership. The unconditioned probability is $\ll\log(2c)/\log X$ by the same weighted-prefix union bound as in \cref{lem:upperweight,thm:upper}. This is a finite crossing event because a prefix first crossing $X$ cannot have last prime larger than $c(X^2+1)$. Finally $\sigma(M)\le M^2$, so $\log(2c)\ll\log(2bM)$. This proves the claim.
\end{proof}

\begin{lemma}[Uniform smooth-part logarithmic moment]\label{lem:smoothmoment}
For $b\ge2$, let $M$ be the random part supported on all primes at most $b$. For any event $A$ determined by these prime valuations with probability $P>0$,
\[
\mathbb E[\mathbf 1_A\log(2bM)]\ll
P\log(2b)\bigl(1+\log(1/P)\bigr).
\]
\end{lemma}
\begin{proof}
With $\theta=1/\log(2b)$, independence and geometric valuations give
\[
\mathbb E M^\theta=\prod_{p\le b}\frac{1-1/p}{1-p^{\theta-1}}\ll1.
\]
For the last bound, $p^{\theta-1}$ is bounded away from one uniformly for $b\ge2$ and $p\ge2$, and $p^\theta-1\ll\theta\log p$ on $p\le b$. The logarithm of the product is $O(\theta\sum_{p\le b}(\log p)/p)=O(1)$ by the elementary prime estimate $\sum_{p\le b}(\log p)/p\ll\log(2b)$. Markov's inequality gives $\Prob(\log M>x\log(2b))\ll e^{-x}$. Integrate $\Prob(A\cap\{\log M>x\log(2b)\})\le\min(P,C e^{-x})$ over $x\ge0$, splitting at $\log(C/P)$ with $C\ge1$. The result follows after adding $P\log(2b)$. These computations are valid under the product of the finitely many geometric valuation laws; equivalently they follow by summing the natural densities of exact smooth-part events and their convergent tails.
\end{proof}

\begin{proof}[Proof of \cref{thm:twoscale}]
The event $A=\{[a,b]\subseteq\Ssum(n)\}$ is determined by $M$ because all contributing divisors are at most $b$. Its probability is $P=D(a,b)>0$. The event for $[a,t]$ implies $A$. Conditional on $M$, apply \cref{lem:continuation} and then sum over its possible values, using \cref{lem:smoothmoment}. This proves \eqref{eq:twoscale}. For $b=a\ge3$ it gives the bound in terms of $d_a$. The next lemma proves the stronger weighted bound without the extra logarithm.
\end{proof}

\subsection{The divisor-in-an-interval weighted estimate}
The bound in terms of $d_a$ loses a logarithm from the general moment inequality. For the particular representation event the extra loss can be removed.

\begin{lemma}[A representation-weighted logarithmic moment]\label{lem:weightedford}
For $a\ge3$ and $M=M_a$ the part supported on primes at most $a$,
\[
 \mathbb E[\mathbf1_{\{a\in\Ssum(n)\}}\log(2aM)]
 \ll (\log a)^{1-\delta}(\log\log a)^{\delta-3/2}.
\]
\end{lemma}
\begin{proof}
Write $L=\log a$, $y=a/L^2$, $h=\log(a/y)=2\log L$. It suffices to prove the estimate for large $a$. Let $H(v,w)$ denote the density of integers having a divisor in $(v,w]$. If there is no divisor in $(y,a]$ and $a$ is representable, the sum of the divisors at most $y$ is at least $a$. Hence
\[
 \mathbf1_{\{a\in\Ssum(n)\}}
 \le \mathbf1_{\{n\text{ has a divisor in }(y,a]\}}
 +\frac1a\sum_{d\le y}d\mathbf1_{d\mid n}.
\]
Under the valuation model, conditional on $d\mid n$, the quotient has the original valuation distribution. Also $M_a(n)=dM_a(n/d)$ for $d\le y$, and $\mathbb E\log M_a=\sum_{p\le a}\log p/(p-1)\ll L$. The second term contributes $O(yL/a)=O(1/L)$ to the weighted expectation.

Ford's divisor-in-an-interval theorem \citep[Theorem 1(v)]{Ford} gives
\[
 H(y,a)\ll F:=L^{-\delta}(\log L)^{\delta-3/2}.
\]
Here the theorem in density form says that $H(v,w)\ll u^\delta(\log(2/u))^{-3/2}$ when $2v\le w\le v^2$ and $u=\log(w/v)/\log v$. It follows from the counting version by taking the integer counting limit with $v,w$ fixed; bounded exceptional small parameters may be absorbed into the constant.

For the moment of $\log M_a$ on the divisor event, expand $\log M_a=\sum_{p\le a}\log p\sum_{k\ge1}\mathbf1_{p^k\mid n}$. Conditional on $p^k\mid n$ use the preceding quotient law. If a divisor of $p^k n'$ lies in $(y,a]$, it has a factorization $p^j d'$ with $0\le j\le k$, $d'\mid n'$. Thus the union bound and the geometric series give
\begin{align*}
 \mathbb E[\log M_a\,\mathbf1_{\{n\text{ has a divisor in }(y,a]\}}]
 &\le H(y,a)\sum_{p\le a}\frac{\log p}{p-1}\\
 &\quad+\sum_{\substack{p\le a,\ j\ge1\\p^j\le a}}
 \frac{\log p}{p^{j-1}(p-1)}H(y/p^j,a/p^j).
\end{align*}
The first term is $O(LF)$ and the terms $j\ge2$ are $O(1)$. For $j=1$ the replacement of $1/(p-1)$ by $1/p$ has bounded total error. If $r=\log(y/p)\le h$, the relevant primes have logarithms in an interval of length at most $2h$, contributing $O(h+1)$ by $\sum_{p\le v}\log p/p=\log v+O(1)$. For $r\ge h$ Ford's estimate is
\[
 H(y/p,a/p)\ll (h/r)^\delta(\log(2r/h))^{-3/2}.
\]
On dyadic ranges $R/2\le r\le R$, $R=L/2^j$, the prime logarithmic weight is $O(R+1)$. For $R\ge\sqrt{Lh}$ the log factor is $\ll(\log(L/h))^{-3/2}$, and summing the geometric series of $R^{1-\delta}$ gives $O(L^{1-\delta}h^\delta(\log(L/h))^{-3/2})=O(LF)$. For the remaining ranges down to $h$, discard the log factor to obtain $O(h^\delta(Lh)^{(1-\delta)/2})=o(LF)$. The near-cutoff $O(h+1)$ is also $o(LF)$. This proves the result, including the additive factor $\log(2a)$ by the unweighted Ford bound.
\end{proof}

Applying \cref{lem:continuation} at $b=a$ and using \cref{lem:weightedford} now proves
\begin{equation}\label{eq:weightedupper}
 D(a,t)\ll\frac{(\log a)^{1-\delta}(\log\log a)^{\delta-3/2}}{\log t}
 \qquad(t\ge a\ge3).
\end{equation}
There is no assumption on the growth rate of $a$ relative to $t$.

\section{Exact finite-state algorithms}\label{sec:exact}
The exact density computations below are independent of the rational certificate used in the lower-bound proof. The sumset decomposition leads to exact values of both single-target and simultaneous interval densities.

\subsection{The valuation model and state recursion}
Let $L_t=\operatorname{lcm}(1,\ldots,t)$. Any subset of divisors with sum at most $t$ uses only divisors $\le t$, so $B(n)=\Ssum(n)\cap[0,t]$ is determined by $n\bmod L_t$. Consequently the densities $d_t$, $D(a,t)$, $\nu_t$ and $E(u,a,t)$ are rational with denominator dividing $L_t$ (for $d_t$ this periodicity is also recorded in \citep[Lemma 8]{Hughes}). Under the uniform measure on the residue classes, the truncated valuations
$V_p=\min(v_p(n),c_p)$, $c_p=\lfloor\log_p t\rfloor$, are independent, with
\[
w_p(e)=\begin{cases}(1-1/p)p^{-e},&0\le e<c_p,\\
p^{-c_p},&e=c_p.\end{cases}
\]
For an integer set $B\subseteq[0,t]$ put
\[
T_{p,e}(B)=\left(\sum_{j=0}^e p^j B\right)\cap[0,t].
\]
Starting from the state $\{0,1\}$ of weight $1$, process primes $p\le t$ successively and replace a state $B$ of weight $w$ by $T_{p,e}(B)$ of weight $ww_p(e)$ for each $0\le e\le c_p$, merging identical states. The product identity \eqref{eq:product} proves by induction that the final weights $w(B)$ are exactly the probabilities of $B(n)=B$. Truncation is valid because the summands are nonnegative and higher powers $p^{c_p+1}$ exceed $t$.

The same table of states gives all of the desired events without further factoring or simulation:
\[
\begin{split}
d_t&=\sum_{B\ni t}w(B),\qquad
D(a,t)=\sum_{B\supseteq[a,t]}w(B),\\
E(u,a,t)&=\sum_{\substack{B\supseteq[a,t]\\{}[0,u+1]\not\subseteq B}}w(B).
\end{split}
\]
For $a>1$, the identity $E(a-1,a,t)=D(a,t)-\nu_t$ also follows directly from the state formula. The state count $N_t$ is the number of terminal states with positive weight. In computations one can keep integer counts by multiplying weights by the partial least common multiple and using bit masks for the sets.

\subsection{Residual-target recursion for single targets}
Separate small primes $p\le\sqrt t$ from the larger primes $q_1,\ldots,q_k$. After the smaller prime steps the random state is $B_0$. A divisor $\le t$ contains at most one of the larger primes, to exponent at most $1$. If $\Pi$ is the random subset of the larger primes present, with independent probabilities $1/q$, the terminal state is
\[
\left(B_0+\sum_{q\in\Pi}qB_0\right)\cap[0,t].
\]
For a set $Y$ of residual targets define $\Phi_i(Y)$ to be the probability that at least one member of $Y$ belongs to the sumset obtained from $B_0$ and the as-yet unprocessed primes $q_i,\ldots,q_k$. Then $\Phi_i(Y)=1$ if $Y\cap B_0\ne\varnothing$, and $\Phi_{k+1}(Y)=0$ otherwise. In all other cases,
\[
\Phi_i(Y)=(1-1/q_i)\Phi_{i+1}(Y)+q_i^{-1}\Phi_{i+1}(Y_i'),
\quad
Y_i'=\{y-q_i x\ge0:y\in Y,\ x\in B_0\}.
\]
Since $0\in B_0$, $Y\subseteq Y_i'$. This follows by conditioning on the presence of $q_i$ and subtracting its possible contributions. Taking the weighted sum of $\Phi_1(\{t\})$ over $B_0$ gives $d_t$. Memoization is useful for single targets; this union-of-targets recursion is not used to infer simultaneous probabilities by multiplying marginals.

\subsection{A residual antichain recursion for simultaneous targets}\label{sec:antichain}
For a fixed $B_0$ the preceding residual recursion extends to joint events, without discarding dependence between targets. At depth $i$, retain a family $\mathcal F$ of sets of nonnegative residuals, one set for each as-yet unsatisfied target. The event is that every set $Y\in\mathcal F$ meets the random remaining sumset
\[
B_0+\sum_{j\ge i,\ q_j\ \mathrm{present}}q_j B_0.
\]
The choices of prime presence are common to all members of the family. Define the maximal possible remainder
\[
M_i=\left(B_0+\sum_{j\ge i}q_jB_0\right)\cap[0,t].
\]
Canonicalize a family at depth $i$ by removing each $Y$ with $Y\cap B_0\ne\varnothing$; replace other members by $Y\cap M_i$. If one becomes empty the event is impossible. Otherwise remove duplicates and any member strictly containing another member. The final result is an antichain of sets under inclusion. These operations preserve the joint event: a satisfied target can use zeros at all future primes, a residual outside $M_i$ cannot be attained, and satisfying a smaller residual set automatically satisfies any of its supersets.

Let $W_i(\mathcal F)$ count successful prime patterns with integer weights of total possible mass $Q_i=\prod_{j\ge i}q_j$. An empty family has weight $Q_i$, whereas an impossible family has weight zero. At a nonterminal canonical family let
\[
\mathcal F'=\bigl\{\{y-q_i x\ge0:y\in Y,\ x\in B_0\}:Y\in\mathcal F\bigr\}.
\]
Then condition on absence or presence of $q_i$, canonicalize at depth $i+1$, and compute
\[
W_i(\mathcal F)=(q_i-1)W_{i+1}(\operatorname{can}_{i+1}(\mathcal F))
+W_{i+1}(\operatorname{can}_{i+1}(\mathcal F')).
\]
The initial family consists of $\{x\}$ for all required targets $x\in[a,t]$. The conditional joint probability is $W_1/Q_1$, and the overall density is its weighted sum over the small-prime states. This proves the correctness of the algorithm by backward induction. The canonical antichains permit memoization without materializing all terminal subset-sum masks; there is no claim of a polynomial worst-case complexity. Appendix~\ref{app:cert} contains the rational gain certificate, and Appendix~\ref{app:joint} contains the antichain implementation. The latter agrees with the full state method on four interval choices at every $t\le30$.

\subsection{Coverage classes and graph compression}\label{sec:graph}
For a short interval $T=[a,t]$, a different decomposition avoids expanding the largest-prime states. First let $B$ be the sumset state after primes at most $t/2$. Every larger prime $q\le t$ is either absent or contributes exactly one new divisor $q$ to the truncated divisor set. No representation at most $t$ uses two of these divisors. Hence a missing target $x\in T\setminus B$ is represented precisely if at least one present larger prime has $x-q\in B$.

For each such $q$ define its coverage set $C_q=\{x\in T\setminus B:x-q\in B\}$. Group primes with the same nonempty coverage set $C$. Their joint absence probability is $A_C/P_C$ where $A_C=\prod_{q:C_q=C}(q-1)$ and $P_C=\prod_{q:C_q=C}q$. All other outcomes in that class cover exactly $C$, and distinct classes are independent. Starting from the empty covered set of integer weight one, update states $U$ and $U\cup C$ with weights $A_C$ and $P_C-A_C$, respectively. The conditional joint density is the weight of the full missing set divided by $\prod_C P_C$. Empty coverage classes can be ignored. This is an exact compressed calculation requiring at most $2^{|T\setminus B|}$ coverage states, independently of how many primes exceed $t/2$.

An additional compression lowers the valuation cutoff to $t/3$. In the following construction assume $t\ge9$, so every prime $q>t/3$ has square exceeding $t$. A representation at most $t$ can use at most two distinct such prime blocks; their only possible nonzero contributions are $q$ and, if $2\in B$, $2q$. A sum using two blocks must use $q+r$ with distinct primes, since $2q+r>t$. These assertions follow either directly from divisors or from \eqref{eq:product}, as $qr>t$ for distinct primes above $t/3$. If $t=9$ the strict cutoff still gives $q,r>3$ and the same conclusion.

For a missing target $x\in T\setminus B$, define the following vertex and edge sets (all primes below belong to $(t/3,t]$):
\begin{align*}
F_x&=\{q:x-q\in B\text{ or }(2\in B\text{ and }x-2q\in B)\},\\
\mathcal E_x&=\{\{q,r\}:q\ne r,\ x-q-r\in B\}.
\end{align*}
A negative residual is not in $B$. Target $x$ is representable if and only if a present vertex in $F_x$ or an edge with both endpoints present occurs. For any nonempty subset $J$ of the missing targets, let $F_J=\bigcup_{x\in J}F_x$ and $\mathcal E_J=\bigcup_{x\in J}\mathcal E_x$. The event that every target in $J$ fails is equivalent to absence of all primes in $F_J$ and selection of an independent set in the graph with remaining vertices and edges $\mathcal E_J$ after deleting the forbidden vertices. Deleting edges incident to $F_x$ in $\mathcal E_x$ beforehand is harmless.

Here independence means that no two vertices joined by an edge are both selected. For a graph on a vertex subset $V$, define its integer-weighted independent-set sum
\[
Z(V)=\sum_{\substack{I\subseteq V\\ I\text{ independent}}}\prod_{q\in V\setminus I}(q-1).
\]
The total possible pattern weight is $\prod_{q\in V}q$. For a vertex $q$ with neighbors $N_V(q)$, exact deletion gives
\[
Z(V)=(q-1)Z(V\setminus\{q\})+
\left(\prod_{r\in N_V(q)}(r-1)\right)
Z(V\setminus(\{q\}\cup N_V(q))).
\]
Isolated vertices contribute factors $q$; this reduction and memoization by vertex set make the graph recurrence small on many instances. The conditional all-failure probability for $J$ is therefore
\[
P_J=\prod_{q\in F_J}(1-1/q)\,
\frac{Z(V_J)}{\prod_{q\in V_J}q},
\]
where $V_J$ consists of the remaining vertices. Finally inclusion-exclusion gives the probability that every missing target succeeds:
\[
\sum_{J\subseteq T\setminus B}(-1)^{|J|}P_J,\qquad P_\varnothing=1.
\]
The number of inclusion-exclusion terms depends on the number of missing targets rather than on the number of large primes. All probabilities are exact rational quantities. This is particularly effective for fixed short windows, not a polynomial-time algorithm for arbitrary intervals.

\subsection{Canonical hypergraph recursion}\label{sec:hyper}
The graph method belongs to a hierarchy of exact recursions. Let $k\ge2$ be an integer, $t\ge k^2$, and let $B$ be a state after primes at most $t/k$. A divisor at most $t$ contains at most one of the remaining primes $q>t/k$ and to exponent at most one. A nonzero contribution from its block is $cq$ with $c\in B\cap[1,k-1]$, and at most $k-1$ such blocks contribute to a representation. For each missing target $x$, define a hypergraph on the remaining primes with edges
\[
 \mathcal H_x=\left\{J:\ 1\le|J|\le k-1,\quad
 x-\sum_{q\in J}c_q q\in B
 \text{ for some }c_q\in B\cap[1,k-1]\right\}.
\]
The target succeeds precisely when the selected primes contain an edge. Edges containing another edge can be deleted without changing the event. This gives a useful canonical antichain, of rank at most $k-1$; witness residuals can be precomputed by the low $k$ bits of $B$.

For simultaneous failure of a subset of the missing targets, take the union of their hypergraphs and again delete supersets. For a canonical family $\mathcal H$ on $V$, let
\[
 Z(V,\mathcal H)=\sum_{\substack{I\subseteq V\\\forall e\in\mathcal H:e\not\subseteq I}}\prod_{q\in V\setminus I}(q-1).
\]
An empty edge makes $Z=0$; an empty family gives $Z=\prod_{q\in V}q$. Isolated vertices contribute factors $q$. A singleton edge $\{q\}$ forces absence, yielding a factor $q-1$ and allowing all edges containing $q$ to be deleted. For other vertices use deletion and contraction:
\begin{align*}
 Z(V,\mathcal H)={}&(q-1)Z(V\setminus\{q\},\operatorname{can}\{e:q\notin e,\ e\in\mathcal H\})\\
 &+ Z(V\setminus\{q\},\operatorname{can}\{e\setminus\{q\}:e\in\mathcal H\}).
\end{align*}
Here contraction includes leaving edges not containing $q$ unchanged, and $\operatorname{can}$ removes duplicates and supersets. The formula holds by conditioning on the absence or presence of $q$. In canonical recursion with only active vertices, factors for the newly isolated vertices must be restored after each branch. The probability of simultaneous failure is $Z(V,\mathcal H)/\prod_{q\in V}q$, giving the joint success probability by the same inclusion-exclusion as above.

This recursion permits the cutoff $t/4$ using hyperedges of rank three, and is valid for all integers $k\le\sqrt t$. It requires no independence assumption between different target events. Appendix~\ref{app:hyper} includes an implementation and exact comparisons with the full-state method on the last five terminal windows for every $16\le t\le30$ at $k=4$, both unrestricted and odd-only. I also checked every admissible $k$ for $4\le t\le40$ on the same terminal windows (or all windows if $t<5$). The reduction trades a smaller valuation-state table for a more complex conditional recursion; there is no universal efficiency assertion.

\subsection{Numerical checks for interval densities}
Table~\ref{tab:windows} gives selected exact computations, using integer state counts and rational arithmetic, rounded only for display. The first and last columns of probabilities are $\nu_t$ and $d_t$. The middle two express joint representation of every member of the corresponding interval, not merely the average of individual densities.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{r r r r r r}
\toprule
$t$&$N_t$&$\nu_t$&$D(\lceil\sqrt t\rceil,t)$&$D(\lceil t/2\rceil,t)$&$d_t$\\
\midrule
10 &17        &0.276190476&0.280952381&0.285714286&0.400000000\\
20 &149       &0.220246420&0.227106227&0.232828059&0.341832162\\
40 &1703      &0.189268614&0.197982811&0.205140053&0.322946760\\
60 &20251     &0.177322393&0.185011979&0.197086908&0.303431948\\
80 &194034    &0.163525914&0.171216325&0.184783989&0.279135450\\
100&906472    &0.154244991&0.162619837&0.177382844&0.255955796\\
120&7578934   &0.154244991&0.163318488&0.179474440&0.278997324\\
\bottomrule
\end{tabular}
\caption{Exact joint and single-target densities (decimal values rounded to nine places).}
\label{tab:windows}
\end{table}

For $t\le12$ the code in the appendix was checked by directly enumerating every $n\bmod L_t$ and running an elementary subset sum algorithm on the divisors $d\le t$. This certifies the listed windows at those sizes and checks the recursion independently. For $1\le t\le30$, the single-target fractions and state counts in my preliminary computations were reproduced exactly. For example,
\[
(d_1,\ldots,d_{12})=
\left(1,\tfrac12,\tfrac23,\tfrac12,\tfrac7{15},\tfrac7{15},
\tfrac{16}{35},\tfrac37,\tfrac{17}{45},\tfrac25,\tfrac{13}{33},\tfrac{43}{99}\right).
\]
For instance $E(59,60,120)=D(60,120)-\nu_{120}\approx 0.025229449$. The sequence $c_t=L_t d_t$ is an integer sequence, and $N_t$ describes the complexity of the finite-state problem. Both may be computed directly from the code. The growth in state counts makes large $t$ impractical for the exact algorithm.

\subsection{Short terminal windows and odd-only checks}
The antichain method also gives the additional results in Table~\ref{tab:oddwindows}. For $t\ge4$, the prime $2$ is among the small primes, and the state $B_0$ contains 2 exactly when the integer is even. Thus for the density with the odd condition imposed, keep only the small-prime states which omit 2, retaining their original weights (do not renormalize). This computes densities in all positive integers, rather than conditional probabilities within the odd integers. I compared this restriction with the full state method for the three intervals $[3,t]$, $[\lceil t/2\rceil,t]$ and $[t,t]$ at each $4\le t\le30$. The values below are exact rational results rounded to nine decimal places.
\begin{table}[htbp]
\centering\small
\begin{tabular}{r r r r r}
\toprule
$t$&$D(t-4,t)$&$E(1,3,t)$&$E(1,t-4,t)$&$E(1,t,t)$\\
\midrule
40&0.237557707&0.002097902&0.015479261&0.064258506\\
60&0.230139982&0.002097902&0.020602773&0.061909925\\
80&0.223580480&0.002097902&0.020006863&0.054431124\\
100&0.216471475&0.002097902&0.020995587&0.045609263\\
120&0.218528315&0.002097902&0.021079999&0.060194253\\
\bottomrule
\end{tabular}
\caption{New exact densities for terminal windows and odd integers.}\label{tab:oddwindows}
\end{table}
The antichain recursion avoids computing states unrelated to the prescribed event. Its advantage is target-dependent: broad intervals may create many residual sets, so it is not invariably faster than the full-state recursion. The exact computations through $t=100$ in Table~\ref{tab:windows} for $a=1$ and $\lceil t/2\rceil$ were also reproduced by the new recursion.

\subsection{Extended exact computations}\label{sec:extended}
Table~\ref{tab:extended} records exact rational densities of narrow windows beyond the earlier range. Displayed values are rounded to nine decimal places; no simulation is used. The coverage method was run for $t=150,180,200,220$. The graph method was run for $t=150,220,260,300$; both single-target densities were also computed at $t=340,360$; the hypergraph method gives both single-target densities at $t=380,400$. The two methods gave precisely the same fractions at $150$ and $220$ for both terminal windows and both parity restrictions. At $t=220$, the prefix state count falls from $13\,848\,357$ at cutoff $110$ to $345\,987$ at cutoff $73$ (a factor of about $40$). At $t=300$ the cutoff-$100$ state count is $2\,423\,536$; at $t=340$ the cutoff-$113$ state count is $24\,190\,975$. At $t=360$ the cutoff-$120$ state count is $24\,549\,597$. These are state counts before the large-prime graph calculation, not full terminal state counts. At cutoff $t/4$, the corresponding prefix state counts at $t=380$ and $400$ are $1\,766\,145$ and $2\,830\,910$, respectively. The smaller cutoff thus substantially reduces the prefix table; these counts alone do not establish the cost of the subsequent hypergraph recursion.
\begin{table}[htbp]
\centering
\small
\begin{tabular}{r r r r r}
\toprule
$t$&$d_t$&$D(t-4,t)$&$E(1,t,t)$&$E(1,t-4,t)$\\
\midrule
150&0.247749453&0.207108109&0.047150046&0.021118682\\
180&0.251996799&0.206813548&0.050034557&0.022355155\\
200&0.237947478&0.201820426&0.044775366&0.024003779\\
220&0.240230446&0.201826558&0.043806164&0.023705547\\
260&0.231551697&0.196396806&0.042273939&0.023392109\\
300&0.233565447&0.195994876&0.045750069&0.023018026\\
340&0.224865042&--&0.040298188&--\\
360&0.234387987&--&0.049246384&--\\
380&0.222504214&--&0.041527493&--\\
400&0.216641602&--&0.040020377&--\\
\bottomrule
\end{tabular}
\caption{Extended exact short-window densities; a dash indicates a value not computed here.}
\label{tab:extended}
\end{table}
The new methods were also checked against the full-state method for every interval at $9\le t\le15$ and all five terminal windows $a=t-4,\ldots,t$ at each $16\le t\le40$, under both unrestricted and odd-only sampling. Appendix~\ref{app:graph} includes the algorithms and these comparisons. No claim is made about the asymptotic complexity of the resulting recursions.

\subsection{Exact fractions and integer sequences}
Table~\ref{tab:exact} records the first thirty exact reduced fractions and the associated integer counts. The sequence is nonmonotone, even for small $t$. For example, $4$ is representable if and only if $3\mid n$ or $4\mid n$, so $d_4=1/4+1/3-1/12=1/2$, whereas $d_3=2/3$. The state counts and numerator sequence in the table are reproducible with the code in the appendix (use the last probability and the least common multiple).
\begin{longtable}{rllrr}\toprule
$t$ & $d_t$ & decimal & $c_t=d_tL_t$ & $N_t$\\\midrule\endhead
1 & $1/1$ & 1.000000 & 1 & 1\\
2 & $1/2$ & 0.500000 & 1 & 2\\
3 & $2/3$ & 0.666667 & 4 & 3\\
4 & $1/2$ & 0.500000 & 6 & 4\\
5 & $7/15$ & 0.466667 & 28 & 7\\
6 & $7/15$ & 0.466667 & 28 & 7\\
7 & $16/35$ & 0.457143 & 192 & 12\\
8 & $3/7$ & 0.428571 & 360 & 13\\
9 & $17/45$ & 0.377778 & 952 & 16\\
10 & $2/5$ & 0.400000 & 1008 & 17\\
11 & $13/33$ & 0.393939 & 10920 & 28\\
12 & $43/99$ & 0.434343 & 12040 & 29\\
13 & $6151/15015$ & 0.409657 & 147624 & 45\\
14 & $1087/3003$ & 0.361971 & 130440 & 51\\
15 & $1802/5005$ & 0.360040 & 129744 & 53\\
16 & $5197/15015$ & 0.346121 & 249456 & 55\\
17 & $555/1547$ & 0.358759 & 4395600 & 82\\
18 & $89239/255255$ & 0.349607 & 4283472 & 92\\
19 & $78121/230945$ & 0.338267 & 78745968 & 141\\
20 & $552611/1616615$ & 0.341832 & 79575984 & 149\\
21 & $1620859/4849845$ & 0.334208 & 77801232 & 156\\
22 & $523443/1616615$ & 0.323790 & 75375792 & 166\\
23 & $280229/780045$ & 0.359247 & 1923491856 & 237\\
24 & $3779353/10140585$ & 0.372696 & 1995498384 & 253\\
25 & $228311/676039$ & 0.337719 & 9041115600 & 278\\
26 & $5418551/16900975$ & 0.320606 & 8582984784 & 318\\
27 & $415249/1322685$ & 0.313944 & 25213919280 & 336\\
28 & $183314459/557732175$ & 0.328678 & 26397282096 & 361\\
29 & $150916721/462120945$ & 0.326574 & 760620273840 & 502\\
30 & $15890417/48474225$ & 0.327812 & 763502756016 & 547\\
\bottomrule
\caption{Exact densities $d_t$ for $t\le30$, the integers $c_t=d_tL_t$ with $L_t=\operatorname{lcm}(1,\dots,t)$ and the numbers $N_t$ of distinct truncated subset-sum sets.}\label{tab:exact}\\\end{longtable}

\section{Sampling at larger scales}
The preceding independent-prime model permits an inexpensive sampler without factoring any integer. For each prime $p\le t$, select it independently with probability $1/p$ and, conditional on selection, draw its geometric valuation: the probability of extending its current exponent is $1/p$. To avoid enumerating all primes, on the integer block $[2^j,2^{j+1})\cap[2,t]$ generate Bernoulli candidates at constant rate $2^{-j}$ using geometric skips, accept a candidate $x$ with probability $2^j/x$, and keep it only if prime. Candidate generation and thinning are independent between integers and between blocks. This gives exactly the required law in the ideal random model: each prime has selection probability $1/p$. Truncating valuations at $\lfloor\log_p t\rfloor$ does not change the distribution of divisors up to $t$. Expected candidate count is $O(\log t)$.

For the selected factors, compute the practical component by the prime-power criterion in Section~\ref{sec:components}, saturating its divisor sum at $t$. If $s\ge t$, accept. Otherwise enumerate the divisors of the rough cofactor not exceeding $t$ as $f_1>\cdots>f_j$, with $\Sigma_i=\sum_{k=i}^j f_k$ and $\Sigma_{j+1}=0$. A depth-first search of the coefficient choices in \eqref{eq:structure} tests $t\in\Ssum(n)$. At step $i$ with remaining target $R$, only consider
\[
\max\left(0,\left\lceil\frac{R-s\Sigma_{i+1}}{f_i}\right\rceil\right)
\le b_i\le \min(s,\lfloor R/f_i\rfloor).
\]
If $R>s\Sigma_i$ prune the branch; if $R=0$ accept it. These are necessary bounds on feasible coefficients, so the ideal decision algorithm is exact. The sample average is an unbiased estimator in the ideal model with binomial standard error $\sqrt{d_t(1-d_t)/M}$ for $M$ independent draws. A practical implementation uses pseudorandom numbers and finite-precision arithmetic.

Table~\ref{tab:mc} reports two 100,000-draw runs of the sampler using seed 42, next to my earlier larger-run estimates. The new runs serve as reproducibility checks, not as high-precision replacements. They were obtained by compiling the C++ implementation and running it separately at the indicated targets. The earlier estimates are from the preliminary manuscript and have not been independently rerun for this table; they are included only as numerical context.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{r r r r}
\toprule
$t$&Earlier estimate of $d_t$&New estimate ($M=10^5$)&New s.e.\\
\midrule
$10^3$&0.20000&--&--\\
$10^4$&0.16662&--&--\\
$10^5$&0.14569&--&--\\
$10^6$&0.13237&0.13246&0.00107\\
$10^8$&0.11322&--&--\\
$10^9$&0.10660&--&--\\
$10^{10}$&0.10164&0.10199&0.00096\\
\bottomrule
\end{tabular}
\caption{Selected Monte Carlo results. The dash denotes no independent rerun.}
\label{tab:mc}
\end{table}

The earlier data show an increase of $(\log t)d_t$ from approximately $1.38$ at $t=10^3$ to $2.34$ at $t=10^{10}$. Corollary~\ref{cor:main} proves the asymptotic lower bound $(\log t)d_t\gg(\log t)^{92/1000}$, and hence divergence irrespective of these numerical observations. The estimate does not give sufficiently explicit numerical constants for comparison to these finite values, and extrapolation of the data is not an inference of an asymptotic.

\section{Discussion and further questions}\label{sec:discussion}
The pointwise envelope now satisfies
\[
 \delta=\liminf_{t\to\infty}\frac{-\log d_t}{\log\log t}
 \le\limsup_{t\to\infty}\frac{-\log d_t}{\log\log t}\le0.908.
\]
The lower estimate is stronger than an unrestricted pointwise estimate because it holds in each fixed practical-component class and has a quantitative version for growing classes. Indeed the odd class alone supplies the entire displayed power improvement. The exponent is certified by rational inequalities and analytic estimates, not fitted to numerical data.

For $a=\lceil\exp((\log t)^\beta)\rceil$, $0<\beta<1$ fixed, the two bounds give
\[
 (\log t)^{-1+0.092\beta}\ll_\beta D(a,t)
 \ll_\beta\frac{(\log t)^{-1+(1-\delta)\beta}}{(\log\log t)^{3/2-\delta}}.
\]
The lower bound also holds for the odd class and, for sufficiently large endpoints, inside any fixed practical-component class. For a fixed lower endpoint the order $1/\log t$ is sharp. For growing lower endpoints there remains a genuine exponent gap; the two-scale inequality can also be used with independently determined intermediate densities rather than the general upper estimate.

The methods leave several natural open questions. The upper-limit exponent may coincide with $\delta$, but the estimates here do not establish this. The finite certificate is not a proof that its parameters are optimal, nor is it an obstruction to other renewals, more prime multipliers, or a different potential. The moving-endpoint exponent gap and the optimal range of uniformity in $V_{a,t}(s)$ remain unresolved; the coefficient-assisted seed gives the range from \cref{cor:growing}, and the sparse seed gives the nearly quadratic range in $\log\log a$ from \cref{cor:roughgrowing} for the more restrictive rough-only event. On the computational side, the canonical hypergraph extension is exact for $k\le\sqrt t$, but its worst-case complexity and utility at much larger targets are not settled here.

The proofs use classical prime estimates, the practical-component asymptotic, the dense-divisor estimate, Vinogradov's theorem, the general prefix estimate and Ford's divisor-in-an-interval theorem. No effective numerical threshold or leading constant for the lower asymptotic is claimed. The exact computation is separate from the Monte Carlo data, which do not constitute an asymptotic proof.

\section*{Computational reproducibility}
The exact density algorithms in the appendices use Python's standard library. The rational renewal certificate uses a small Python program for power bounds and integer arithmetic in C++17 for the finite recursion, followed by exact power comparisons in Python. The appendices contain the code required for the exact densities and the renewal certificate; the separate Monte Carlo sampler is linked below. The preliminary computation programs and C++ sampler are at \url{https://github.com/marik-11/sum_of_distinct_divisors}; for the two reruns in Table~\ref{tab:mc}, the sampler was compiled with \texttt{g++ -O2} and invoked with the target, sample count $100000$, and seed $42$.

\appendix
\section{Self-contained exact computation}
In the following program a bit represents each integer in $[0,t]$. All weights are integer counts until conversion to fractions. Enumerating an interval mask gives the joint event directly. The brute-force check uses a separate divisor enumeration for four intervals at each $t\le12$. Run with arguments \texttt{10 20 40 60 80 100 120}. The final row requires substantial memory.
\begin{Verbatim}[fontsize=\small]
from fractions import Fraction
from math import isqrt, lcm
import sys

def primes_upto(t):
    s=bytearray(b'\x01')*(t+1)
    s[:2]=b'\x00\x00'
    for p in range(2,isqrt(t)+1):
        if s[p]:
            s[p*p::p]=b'\x00'*((t-p*p)//p+1)
    return [p for p in range(2,t+1) if s[p]]

def state_counts(t, limit=None):
    mask=(1<<(t+1))-1
    states={3:1}
    denominator=1
    for p in primes_upto(t if limit is None else limit):
        powers=[1]
        while powers[-1]*p<=t:
            powers.append(powers[-1]*p)
        c=len(powers)-1
        weights=[(p-1)*p**(c-e-1) for e in range(c)]+[1]
        denominator*=p**c
        new={}
        for B,w in states.items():
            cur=B
            new[cur]=new.get(cur,0)+w*weights[0]
            for e in range(1,c+1):
                shifts=B
                v=0
                while shifts:
                    bit=shifts&-shifts
                    k=(bit.bit_length()-1)*powers[e]
                    if k>t:
                        break
                    v|=cur<<k
                    shifts^=bit
                cur=v&mask
                new[cur]=new.get(cur,0)+w*weights[e]
        states=new
    assert sum(states.values())==denominator
    return states, denominator

def estimates(t):
    st,L=state_counts(t)
    assert L==lcm(*range(1,t+1))
    bounds=[1,isqrt(t)+(isqrt(t)**2<t),(t+1)//2,t]
    weights=[]
    for a in bounds:
        need=((1<<(t+1))-1)^((1<<a)-1)
        weight=sum(w for B,w in st.items() if B&need==need)
        weights.append(Fraction(weight,L))
    return len(st),bounds,weights

def brute(t,a):
    mask=(1<<(t+1))-1
    need=mask^((1<<a)-1)
    L=lcm(*range(1,t+1))
    count=0
    for n in range(1,L+1):
        B=1
        for d in range(1,t+1):
            if n%d==0: B=(B|(B<<d))&mask
        count+=(B&need==need)
    return Fraction(count,L)

if __name__=='__main__':
    for t in range(1,13):
        N,aa,values=estimates(t)
        assert all(v==brute(t,a) for a,v in zip(aa,values)),t
    print('brute force verified t<=12 (four windows)',flush=True)
    for t in map(int,sys.argv[1:]):
        N,aa,values=estimates(t)
        print(t,N,aa,[str(v) for v in values],
              [f'{float(v):.9f}' for v in values],flush=True)
\end{Verbatim}

\section{Rational certificate for the adaptive kernel}\label{app:cert}
All numbers in the certificate are rational lower bounds. Write $Q=10^{14}$. The following Python program generates a table at mesh $1/N$ of lower bounds for $s^{-\eta}$. In the argument reduction $t\in[1,2]$, the logarithm series uses $z=(t-1)/(t+1)$ and a geometric upper bound on its omitted positive terms. The polynomial $1-v+v^2/2-v^3/6$ is a lower bound for $e^{-v}$ for $v\ge0$ and is decreasing; thus an upper bound on $v=\eta\log s$ gives the desired lower bound. For $s\le1$ use one.
\begin{Verbatim}[fontsize=\small]
import sys
from fractions import Fraction as F
N,E=map(int,sys.argv[1:]);Q=10**14
def log_upper(t):
    z=(t-1)/(t+1)
    return 2*sum((z**(2*j+1)/(2*j+1) for j in range(12)),F(0))+2*z**25/(25*(1-z*z))
L2=log_upper(F(2))
with open('powers.txt','w') as f:
 for s in range(0,60*N+1):
    if s<=N: f.write(str(Q)+'\n');continue
    x=F(s,N);k=0
    while x>2:x/=2;k+=1
    z=F(E,1000)*(k*L2+log_upper(x))
    v=1-z+z*z/2-z**3/6
    f.write(str(int(v*Q))+'\n')
\end{Verbatim}
Save as \texttt{powers.py} and run \texttt{python3 powers.py 360 92}. The next program implements the finite backward recursion. Entries are integer lower numerators with denominator $Q$; the two arrays correspond to the ready and nonready statuses. The arrays of cumulative sums give the sum of the next-bin rewards weighted by $1/(j(j+1))$, and the terminal-probability arrays give the contribution of the immediate-terminal derivative correction. All divisions are of nonnegative integers, except exact algebraic subtractions inside the positive reward formula. The 128-bit temporary products are sufficient for the displayed parameters.
\begin{Verbatim}[fontsize=\small]
#include <bits/stdc++.h>
using namespace std;
using i64=long long; using I=__int128_t;
const i64 Q=100000000000000LL;
int main(int argc,char**argv){
 int N=atoi(argv[1]), E=atoi(argv[2]),Umax=atoi(argv[3])*N, M=atoi(argv[4]);
 // R0 is the lower bound on log(g)/log(S), in units 1/N.
 int R0=atoi(argv[5]), K=atoi(argv[6]), Cap=atoi(argv[7]);
 vector<i64> pw; i64 zz; ifstream fi("powers.txt");while(fi>>zz)pw.push_back(zz);
 // b = 9/40 * eta*(1-eta)
 const i64 bn=9LL*E*(1000-E),bd=40LL*1000*1000;
 int O=N+R0, Xmax=2*Umax+3*N;
 vector<i64> vr(Xmax+2),vn(Xmax+2),pr(Xmax+3),pn(Xmax+3),tr(Xmax+3),tn(Xmax+3),rr(Xmax+2),rn(Xmax+2);
 auto reward=[&](int u,int v,int x,int m){
  int g=N+(m-2)*v-u-1, s=g+x;
  I num=I(g)*s*bd+I(E)*x*s*(bd/1000)-I(bn)*x*x;
  i64 r=(I(pw[s])*num)/(I(N)*s*bd);
  if(K){
    // z = min((R0+u)/N, Cap/1000 * (g+x)/N)
    int z1000=min(1000*(R0+u),Cap*s);
    int c=(z1000+999)/1000; // round up only in the lower power factor
    i64 bon=I(pw[c])*z1000/(1000*N);
    r+=I(K)*bon/1000;
  }
  return r;
 };
 i64 total=0;
 for(int u=N;u<Umax;u++){
   for(int v=u+1;v<=u+N-1;v++){
     int B=u+v+2-N; int H=B+N;
     fill(vr.begin()+v,vr.begin()+H+1,0);fill(vn.begin()+v,vn.begin()+H+1,0);
     auto readynow=[&](int x,int m){
        if(u+1<=O)return true;
        if(x+1>u+O)return false;
        // first q and m-2 extra candidates, upper bound by current x
        return (O+u-v-1)+(m-2)*(O+u-x-1)>=u+1-O;
     };
     for(int m=M;m>=2;m--){
        if(m<M){
          pr[v]=pn[v]=tr[v]=tn[v]=0;
          for(int y=v+1;y<=H;y++){
             auto val=readynow(y,m+1)?vr[y]:vn[y];
             pr[y]=pr[y-1]+vr[y]/(1LL*y*(y+1));
             pn[y]=pn[y-1]+val/(1LL*y*(y+1));
             tr[y]=tr[y-1]+(y>=B?Q/(1LL*y*(y+1)):0);
             tn[y]=tn[y-1]+(y>=B&&readynow(y,m+1)?Q/(1LL*y*(y+1)):0);
          }
        }
        for(int x=v;x<=H;x++){
           if(x>=B && m>=3)rr[x]=reward(u,v,x,m);
           else if(m<M){
              int h=min(H,x+N-1);
              rr[x]=h>x?x*(pr[h]-pr[x]):0;
              if(m>=3 && h>x)rr[x]+=I(x)*(tr[h]-tr[x])*55*(x-v)/(100*N);
           }else rr[x]=0;
           if(m<M && x+1<=u+O){
              int h=min(H,x+N-1);
              rn[x]=h>x?x*(pn[h]-pn[x]):0;
              if(m>=3 && h>x)rn[x]+=I(x)*(tn[h]-tn[x])*55*(x-v)/(100*N);
           }else rn[x]=0;
        }
        swap(vr,rr);swap(vn,rn);
     }
     i64 val=readynow(v,2)?vr[v]:vn[v];
     total+=I(N)*val/(1LL*(u+1)*v*(v+1));
   }
 }
 cout<<N<<" "<<E<<" "<<R0<<" "<<K<<" "<<Cap<<" "<<total<<" "<<fixed<<setprecision(12)<<double(total)/Q<<"\n";
}
\end{Verbatim}
Save as \texttt{dp.cpp}, compile with \texttt{g++ -O3 -std=c++17 dp.cpp -o dp}, and invoke \texttt{./dp 360 92 3 7 r0 53 300} for each row's integer \texttt{r0}. The following script performs the final comparisons of the returned integers with the required thresholds, without any floating-point arithmetic, and also proves the dense surplus bound by lower sums. On each cell $[i/N,(i+1)/N]$ the value of $f$ is at least the first sum at the right endpoint minus the decreasing second term at the left endpoint. For a point in that cell, keep only whole cells above it and bound $\lambda\rho$ from below by $\lambda i/N$.
\begin{Verbatim}[fontsize=\small]
from fractions import Fraction as F
import subprocess
rs=[0,1,3,6,12,24,36,54,72,90,99,108]
js=[7481648444826,7518188157074,7589446780923,
    7691925847465,7881912548822,8208277504154,
    8473658134316,8780199283683,9001704739088,
    9159892816779,9220575322441,9271294232285]
eta=F(92,1000); alpha=1-eta; k=F(53,1000)
for i,(r,J) in enumerate(zip(rs,js)):
    out=subprocess.check_output(
        ['./dp','360','92','3','7',str(r),'53','300'])
    assert int(out.split()[5])==J
    end=F(rs[min(i+1,len(rs)-1)],360)
    q=(F(J,10**14)-eta+F(17,80)*alpha*eta)/k
    assert q>0 and q**250>end**227
    q-=F(1,30000)/k
    assert q>0 and q**250>end**227
N=400; M=10; lam=F(9,40)
cells=[]
for j in range(M):
    a,b=F(j,M),F(j+1,M)
    w=(b*b-a*a)/2
    cells.append((w,(b**3-a**3)/(3*w)))
f=[]
for i in range(N):
    x,y=F(i+1,N),F(i,N)
    v=F(0)
    for w,t in cells:
        z=t*x
        v+=w*(1-(z-z*z/2+z**3/3)/10)/(1+z)
    v-=lam*(1-F(9,100)*y/(1+y))/(1+y)
    f.append(v)
assert min(f)>0
g=F(0); mn=lam
for i in range(N-1,-1,-1):
    mn=min(mn,lam*F(i,N)+g)
    g+=f[i]/N
assert mn>F(17,80)
assert mn>F(1063,5000) # 0.2126
\end{Verbatim}

\section{Joint residual recursion}\label{app:joint}
This function uses \texttt{primes\_upto} and \texttt{state\_counts} from the first appendix, and can be appended to that program. The optional prime bound in \texttt{state\_counts} is used to restrict the valuation recursion to small primes. With the optional argument \texttt{odd=True} ($t\ge4$), the function returns the unnormalized density restricted to odd integers. The tests below compare joint densities without any floating-point arithmetic.
\begin{Verbatim}[fontsize=\small]
def split_density(t,a,odd=False):
    from functools import lru_cache
    from math import prod
    if not 1<=a<=t: raise ValueError('invalid interval')
    if odd and t<4: raise ValueError('odd mode needs t>=4')
    st,L=state_counts(t,isqrt(t))
    qs=[q for q in primes_upto(t) if q>isqrt(t)][::-1]
    k=len(qs); mask=(1<<(t+1))-1
    den=[1]*(k+1)
    for i in range(k-1,-1,-1): den[i]=qs[i]*den[i+1]
    total=0
    for B,w in st.items():
        if odd and B&4: continue
        if B&(((1<<(t+1))-1)^((1<<a)-1))==(((1<<(t+1))-1)^((1<<a)-1)):
            total+=w*den[0]; continue
        shifts=[]
        for q in qs:
            bb=B; ss=[]
            while bb:
                bit=bb&-bb; bb^=bit
                x=q*(bit.bit_length()-1)
                if x>t: break
                ss.append(x)
            shifts.append(ss)
        H=[0]*(k+1); H[k]=B
        for i in range(k-1,-1,-1):
            z=0
            for x in shifts[i]: z|=H[i+1]<<x
            H[i]=z&mask
        def canon(i,fam):
            ys=set()
            for y in fam:
                if y&B: continue
                y &= H[i]
                if not y: return None
                ys.add(y)
            out=[]
            for y in sorted(ys,key=lambda y:(y.bit_count(),y)):
                if not any(x&y==x for x in out): out.append(y)
            return tuple(out)
        @lru_cache(None)
        def solve(i,fam):
            if fam is None: return 0
            if not fam: return den[i]
            if i==k: return 0
            no=canon(i+1,fam)
            yes=[]
            for y in fam:
                z=0
                for x in shifts[i]: z|=y>>x
                yes.append(z)
            return (qs[i]-1)*solve(i+1,no)+solve(i+1,canon(i+1,yes))
        total+=w*solve(0,canon(0,[1<<x for x in range(a,t+1)]))
        solve.cache_clear()
    return Fraction(total,L*den[0])

\end{Verbatim}

\begin{Verbatim}[fontsize=\small]
for t in range(1,31):
    N,aa,vals=estimates(t)
    assert [split_density(t,a) for a in aa]==vals,t
for t in range(4,31):
    st,L=state_counts(t)
    for a in (3,(t+1)//2,t):
        need=((1<<(t+1))-1)^((1<<a)-1)
        w=sum(w for B,w in st.items()
              if not B&4 and B&need==need)
        assert split_density(t,a,True)==Fraction(w,L)
\end{Verbatim}

\section{Coverage and graph algorithms}\label{app:graph}
The following functions use \texttt{state\_counts} and \texttt{primes\_upto} from Appendix A. They implement the two compressed recurrences in \cref{sec:graph}. If \texttt{st,L} are already provided, they must be the exact state counts at the corresponding cutoff. The optional odd restriction retains the original unconditional weights.
\begin{Verbatim}[fontsize=\small]
def cover_density(t,a,odd=False,st=None,L=None):
    from math import prod
    if t<4 or not 1<=a<=t: raise ValueError('invalid interval')
    if st is None: st,L=state_counts(t,t//2)
    qs=[q for q in primes_upto(t) if q>t//2]
    Q=prod(qs); need=(1<<(t-a+1))-1
    tot=0
    for B,w in st.items():
        if odd and B&4: continue
        missing=need&~(B>>a)
        if not missing: tot+=w*Q;continue
        # classes of missing-target coverage
        groups={}
        union=0
        for q in qs:
            shift=a-q
            coverage=(B>>shift if shift>=0 else B<<(-shift))&missing
            union|=coverage
            if coverage:
                p,A=groups.get(coverage,(1,1));groups[coverage]=(p*q,A*(q-1))
        if union!=missing:continue
        dp={0:1}; den=1
        for c,(p,A) in groups.items():
            nd={}
            for s,val in dp.items():
                nd[s]=nd.get(s,0)+val*A
                y=s|c;nd[y]=nd.get(y,0)+val*(p-A)
            dp=nd;den*=p
        tot+=w*dp.get(missing,0)*(Q//den)
    return Fraction(tot,L*Q)
\end{Verbatim}
\begin{Verbatim}[fontsize=\small]
def graph_density(t,a,odd=False,st=None,L=None):
    from math import prod
    from functools import lru_cache
    if t<9 or not 1<=a<=t: raise ValueError('invalid interval')
    if st is None: st,L=state_counts(t,t//3)
    qs=[q for q in primes_upto(t) if q>t//3]
    k=len(qs);allv=(1<<k)-1
    Q=prod(qs); total=0
    pairs=[(i,j,qi+qj) for i,qi in enumerate(qs)
           for j,qj in enumerate(qs[:i]) if qi+qj<=t]
    @lru_cache(maxsize=200000)
    def mass(mask,absent=False):
        if not mask: return 1
        bit=mask&-mask; i=bit.bit_length()-1
        return (qs[i]-absent)*mass(mask^bit,absent)
    for B,w in st.items():
        if odd and B&4:continue
        missing=[x for x in range(a,t+1) if not B>>x&1]
        if not missing: total+=w*Q;continue
        forbidden=[]; edge_sets=[]
        for x in missing:
            f=0
            for i,q in enumerate(qs):
                if q>x:break
                if (B>>(x-q)&1 or B&4 and 2*q<=x and B>>(x-2*q)&1):
                    f|=1<<i
            es=tuple((i,j) for i,j,s in pairs
                     if s<=x and B>>(x-s)&1 and not f&(1<<i|1<<j))
            forbidden.append(f);edge_sets.append(es)
            if not f and not es:break
        else:
            result=Q
            for mask in range(1,1<<len(missing)):
                f=0;es=set()
                for i in range(len(missing)):
                    if mask>>i&1:f|=forbidden[i];es.update(edge_sets[i])
                adj=[0]*k;active=0
                for i,j in es:
                    if f&(1<<i|1<<j):continue
                    adj[i]|=1<<j;adj[j]|=1<<i
                    active|=(1<<i|1<<j)
                @lru_cache(None)
                def independent(v):
                    if not v:return 1
                    ii=-1;mx=0;vs=v
                    isolated=0
                    while vs:
                        bit=vs&-vs;vs^=bit;i=bit.bit_length()-1
                        degree=(adj[i]&v).bit_count()
                        if degree==0:isolated|=bit
                        elif degree>mx:mx=degree;ii=i
                    if isolated:return mass(isolated)*independent(v^isolated)
                    nn=adj[ii]&v; rem=v^(1<<ii)
                    return (qs[ii]-1)*independent(rem)+mass(nn,True)*independent(rem^nn)
                fail=mass(f,True)*mass(allv^(f|active))*independent(active)
                independent.cache_clear()
                result+=(-1)**mask.bit_count()*fail
            assert 0<=result<=Q
            total+=w*result
    return Fraction(total,L*Q)
\end{Verbatim}
The following checks can be appended to the program. The graph and coverage methods are compared with the full-state method on every interval for $9\le t\le15$, and on all five terminal windows for $16\le t\le40$, with and without the odd condition.
\begin{Verbatim}[fontsize=\small]
for t in range(9,41):
    st,L=state_counts(t)
    st2,L2=state_counts(t,t//2)
    st3,L3=state_counts(t,t//3)
    for a in (range(1,t+1) if t<=15 else range(t-4,t+1)):
        need=((1<<(t+1))-1)^((1<<a)-1)
        for odd in (False,True):
            v=Fraction(sum(w for B,w in st.items()
              if B&need==need and (not odd or not B&4)),L)
            assert cover_density(t,a,odd,st2,L2)==v
            assert graph_density(t,a,odd,st3,L3)==v
\end{Verbatim}
For large targets, compute the state table once, e.g. \texttt{st,L=state\_counts(300,100)}, then call \texttt{graph\_density(300,296,False,st,L)}. Single-target and joint results can be computed separately. The large rows require memory and running time that depend on the cutoff and interval width.

\section{Hypergraph recursion}\label{app:hyper}
Append the following program to the functions of Appendix A. The function returns the unrestricted and odd-only densities together, both in the original integer population. It uses exact integer arithmetic and memoizes canonical hyperedge families with their isolated-vertex factors accounted for separately.
\begin{Verbatim}[fontsize=\small]
from itertools import combinations, product
from math import prod
from functools import lru_cache
def hyper_density(t,a=None,k=4,st=None,L=None):
    if a is None:a=t
    assert t>=k*k and k>=2
    if st is None:st,L=state_counts(t,t//k)
    qs=[q for q in primes_upto(t) if q>t//k]
    n=len(qs);allv=(1<<n)-1;Q=prod(qs)
    @lru_cache(maxsize=500000)
    def mass(mask,absent=False):
        if not mask:return 1
        bit=mask&-mask
        return (qs[bit.bit_length()-1]-absent)*mass(mask^bit,absent)
    def canon(es):
        out=[];seen=set()
        for e in sorted(set(es),key=lambda x:(x.bit_count(),x)):
            if 0 in seen:continue
            h=(e-1)&e
            while h:
                if h in seen:break
                h=(h-1)&e
            if h:continue
            seen.add(e);out.append(e)
        return tuple(out)
    @lru_cache(maxsize=200000)
    def fail(es):
        if not es:return 1
        if not es[0]:return 0
        active=0
        for e in es:active|=e
        singles=0
        for e in es:
            if e.bit_count()==1:singles|=e
            else:break
        if singles:
            es2=tuple(e for e in es if not e&singles)
            rest=0
            for e in es2:rest|=e
            return mass(singles,True)*mass(active&~(singles|rest))*fail(es2)
        count={}
        for e in es:
            while e:
                b=e&-e;e^=b;count[b]=count.get(b,0)+1
        b=max(count,key=count.get);i=b.bit_length()-1
        rest=active^b
        a0=tuple(e for e in es if not e&b)
        a1=canon(e&~b for e in es)
        v0=v1=0
        for e in a0:v0|=e
        for e in a1:v1|=e
        return (qs[i]-1)*mass(rest&~v0)*fail(a0)+mass(rest&~v1)*fail(a1)
    # Witness table depends only on the small sums 1,..., k-1.
    @lru_cache(maxsize=None)
    def witness(low,x):
        d={}
        for j in range(1,k):
            for inds in combinations(range(n),j):
                if sum(qs[i] for i in inds)>x:continue
                allowed=[[c for c in range(1,min(k-1,x//qs[i])+1)
                          if low>>c&1] for i in inds]
                mask=sum(1<<i for i in inds)
                for cs in product(*allowed):
                    s=sum(qs[i]*c for i,c in zip(inds,cs))
                    if s<=x:d.setdefault(x-s,set()).add(mask)
        return tuple((v,tuple(es)) for v,es in d.items())
    total=odd=0
    for B,w in st.items():
        missing=[x for x in range(a,t+1) if not B>>x&1]
        if not missing:result=Q
        else:
            low=B&((1<<k)-1)
            lists=[]
            for x in missing:
                es=canon(e for v,ee in witness(low,x) if B>>v&1 for e in ee)
                if not es:break
                lists.append(es)
            else:
                result=Q
                for j in range(1,1<<len(lists)):
                    es=canon(e for i,ee in enumerate(lists) if j>>i&1 for e in ee)
                    active=0
                    for e in es:active|=e
                    result+=(-1)**j.bit_count()*mass(allv^active)*fail(es)
                assert 0<=result<=Q
                total+=w*result
                if not B&4:odd+=w*result
            continue
        total+=w*result
        if not B&4:odd+=w*result
    return Fraction(total,L*Q),Fraction(odd,L*Q)

\end{Verbatim}
The following checks compare it against the complete valuation-state recursion for 75 intervals, each with and without the odd restriction.
\begin{Verbatim}[fontsize=\small]
for t in range(16,31):
    st,L=state_counts(t,t//4)
    full,Lf=state_counts(t)
    for a in range(t-4,t+1):
        d,o=hyper_density(t,a,4,st,L)
        need=((1<<(t+1))-1)^((1<<a)-1)
        assert d==Fraction(sum(w for B,w in full.items() if B&need==need),Lf)
        assert o==Fraction(sum(w for B,w in full.items() if B&need==need and not B&4),Lf)
# Further checks over all admissible cutoffs.
for t in range(4,41):
    full,Lf=state_counts(t)
    for k in range(2,isqrt(t)+1):
        st,L=state_counts(t,t//k)
        for a in range(max(1,t-4),t+1):
            d,o=hyper_density(t,a,k,st,L)
            need=((1<<(t+1))-1)^((1<<a)-1)
            assert d==Fraction(sum(w for B,w in full.items() if B&need==need),Lf)
            assert o==Fraction(sum(w for B,w in full.items()
                                   if B&need==need and not B&4),Lf)
\end{Verbatim}

\end{document}